\documentclass{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\hypersetup{pdftitle={The infimum of the top-k Switch load-balancing loss}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{table}{Table}{Tables}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\bC}{\mathbf{C}}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\pp}[1]{\left(#1\right)_+}
\newcommand{\vtx}{\mathsf{v}}
\newcommand{\dif}{\mathsf{d}}

\begin{document}

\title{The infimum of the top-$k$ Switch load-balancing loss}
\author{Kunal Tyagi}

\begin{abstract}
A mixture-of-experts router sends each token to $k$ of $N$ experts. The
Switch load-balancing loss is $L=N\sum_i f_iP_i$, where $f_i$ is the share of
all selections that go to expert $i$ and $P_i$ is the mean router probability
of expert $i$. Perfectly even routing gives $L=1$, but smaller values are
possible. For every $2\le k\le N$ we determine the infimum of $L$ over all
finite batches of strictly positive probability vectors with a strict top-$k$
selection:
\[
 \inf L=\min\left\{\frac{N}{k(N-k+1)},\ \frac{Nk}{\fl{(N+k)^2/4}}\right\}.
\]
The first value is approached when $k-1$ fixed experts are selected for every
token with vanishing probability. The second is approached when about
$(N-k)/2$ experts are never selected; this family is due to Tao et al. The
first value is the minimum exactly when $N\le 4k^2-3k$. The lower bound is
proved for a standard quadratic program on a simplex of extreme row types.
Finitely many cases, all with $N\le63$, use exact rational certificates, which
are supplied. All other cases, including every case with $N\ge64$ and every
case with $k\ge5$ and $N\ge25$, are proved analytically. For example, the
infimum is $4/7$ for $8$ experts with top-$2$ selection, $4/15$ for $48$
experts with top-$4$, and $8/57$ for $64$ experts with top-$8$.
\end{abstract}

\subjclass[2020]{90C20, 68T07}
\keywords{Mixture of experts, load balancing, standard quadratic program,
computer-assisted proof}

\maketitle

\section{Introduction}\label{sec:intro}

A mixture-of-experts layer sends each token to $k$ of its $N$ experts. Training
usually adds an auxiliary loss that should spread the selections evenly over the
experts. The most widely used one is the loss of Fedus, Zoph and Shazeer
\cite[eqs.~(4)--(6)]{fedus2022switch}, introduced for $k=1$:
\begin{equation}\label{eq:switch}
 L=N\sum_{i=1}^N f_iP_i .
\end{equation}
Here $f_i$ is the fraction of all selections in a batch that go to expert $i$,
and $P_i$ is the mean probability that the router assigns to expert $i$. We use
the top-$k$ form of Tao et al.\ \cite[eqs.~(30) and (38)]{tao2026olmocore}. The
probabilities are normalized over all $N$ experts before selection, and the
counts are taken before any capacity limit. Under perfectly even routing,
$f_i=P_i=1/N$ and $L=1$. It is known that $L$ can be smaller than one
\cite[Section~10.7]{tao2026olmocore}, \cite{liu2027dead}. The vector $f$ counts
hard selections while $P$ averages soft scores, and the two can point in
opposite directions. This paper determines how small $L$ can be for every
$2\le k\le N$.

\subsection{The result}
Let $N\ge k\ge 2$ and put
\[
 M=N-k+1,\qquad K=\frac{\fl{(N+k)^2/4}}{k^2},\qquad R=\max(M,K),\qquad
 N_0=4k^2-3k .
\]

\begin{theorem}\label{thm:main}
Let $2\le k\le N$. Over all finite batches of strictly positive probability
vectors with a strict top-$k$ selection \textup{(\cref{def:tables})},
\begin{equation}\label{eq:main}
 \inf L=\frac{N}{kR}
 =\min\left\{\frac{N}{k(N-k+1)},\ \frac{Nk}{\fl{(N+k)^2/4}}\right\}.
\end{equation}
The first term is the minimum if and only if $N\le N_0$, and the second if and
only if $N=k$ or $N\ge N_0$.
\end{theorem}

\begin{remark}\label{rem:which}
At $N=k$ both terms in \eqref{eq:main} equal $1$. The pairs $(N,k)$ listed in
\cref{tab:cert} rely on exact computer checks in rational arithmetic. All other
pairs have analytic proofs. These include all pairs with $N\ge64$ and all pairs
with $k\ge5$ and $N\ge25$.
\end{remark}

The two values come from two limiting patterns (\cref{sec:constructions}). In
the \emph{vertex} pattern, the same $k-1$ experts are selected for every token
but receive vanishing probability. Each of the other $M$ experts is the remaining
selection on a $1/M$ share of the tokens and receives almost all of the
probability of those tokens. In the \emph{diffuse} pattern, $A=\fl{(N+k)/2}$
experts share the selections evenly. The other $N-A$ experts are never
selected, yet on every token they receive the same probability as the selected
experts. This second family is given by Tao et al.\
\cite[eq.~(52)]{tao2026olmocore}. The vertex pattern is better below the
crossover $N_0=4k^2-3k$ and the diffuse pattern above it.

\Cref{tab:configs} lists the value of \eqref{eq:main} for some layer sizes. The
configurations with $8$ experts and $2$ selections, $48$ routed experts and $4$
selections, and $64$ experts and $8$ selections are those of Mixtral
\cite{jiang2024mixtral}, of a model studied by Tao et al.\
\cite[Section~16.3]{tao2026olmocore}, and of OLMoE \cite{muennighoff2025olmoe}.
These are values of the loss at the stated dimensions. They do not describe the
routers trained in those works.

\begin{table}[t]
\caption{The infimum \eqref{eq:main} for some layer sizes. ``Proof'' says
whether the lower bound for that pair is analytic or uses a computer check.}
\label{tab:configs}
\begin{tabular}{@{}rrrlll@{}}
\toprule
$N$ & $k$ & $N_0$ & $\inf L$ & limiting pattern & proof\\
\midrule
8 & 2 & 10 & $4/7\approx0.5714$ & vertex & computer check\\
10 & 2 & 10 & $5/9\approx0.5556$ & both & computer check\\
48 & 4 & 52 & $4/15\approx0.2667$ & vertex & computer check\\
64 & 8 & 232 & $8/57\approx0.1404$ & vertex & analytic\\
128 & 8 & 232 & $16/121\approx0.1322$ & vertex & analytic\\
256 & 8 & 232 & $128/1089\approx0.1175$ & diffuse & analytic\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Earlier work and what is new}
Fedus, Zoph and Shazeer \cite{fedus2022switch} introduced the loss
\eqref{eq:switch} for $k=1$. Earlier balancing terms for sparsely gated layers
appear in \cite{shazeer2017outrageously}. Tao et al.\
\cite[Section~10.7]{tao2026olmocore} observe that the loss can be below one.
They compute the infimum $7/8$ for two experts and top-$1$ selection, and they
give the diffuse family with value $Nk/[A(N-A+k)]$ for $A\ge k$ active experts
\cite[eq.~(52)]{tao2026olmocore}. They state that they do not claim that this
value is optimal. Liu et al.\ \cite{liu2027dead} prove the sharp top-$1$ value
$N/\fl{(N+1)^2/4}$ for $N\ge3$ \cite[Theorem~4.1]{liu2027dead}. Their proof
describes the closed top-$1$ cells through their extreme points
\cite[Theorem~3.1]{liu2027dead} using a telescoping decomposition
\cite[Appendix~A, eq.~(16)]{liu2027dead}. For top-$2$ they give the diffuse
construction \cite[Proposition~F.1]{liu2027dead}. Theorem and equation numbers
for \cite{liu2027dead} refer to the submitted version on OpenReview. The
numbering of the final version may differ.

For $k=1$, formula \eqref{eq:main} reduces to the value of Liu et al.\ when
$N\ge3$, because then $K\ge M$. At $N=2$, $k=1$ it gives $1$, while the true
infimum is $7/8$. So for $k=1$ a mixture of the two row types can beat both
pure patterns. Part of our proof shows that this does not happen for $k\ge2$.

New in this paper are the vertex pattern for $k\ge2$, the lower bound that
matches the smaller of the two values for every $2\le k\le N$, and the
crossover at $N_0=4k^2-3k$. In particular the diffuse value of
\cite[eq.~(52)]{tao2026olmocore} is optimal exactly when $N\ge N_0$. We are not
aware of an earlier statement of these facts. The reduction to a quadratic
program on a simplex and its first-order conditions are standard
\cite{bomze1998standard}. We do not present them as new.

\subsection{Method}
\Cref{sec:tables} reduces the problem to the minimization of a quadratic form
$C(\nu)=x(\nu)^\top P(\nu)$ over the simplex of a finite set of extreme row
types (``atoms''). This is a standard quadratic program in the sense of Bomze
\cite{bomze1998standard}. Two simple global estimates settle the range
$N\le(k-1)^2$ (\cref{sec:tests}). For larger $N$ we fix a minimizer, scale it,
and split the scaled objective into a sum of contributions of single experts
(\cref{sec:structure}). Experts with request mass above two are treated
differently from the others. The contributions of the first kind are bounded by
a Cauchy--Schwarz estimate in terms of a single number $Y$ that measures how
far the others are from mass two. The others are bounded by a one-dimensional
maximization. This gives analytic proofs for $k\ge5$
(\cref{sec:many}). For $k=4$, $k=3$ and $k=2$ the same estimates leave
families of rational inequalities in one or two continuous parameters on
bounded ranges, which we verify by exact subdivision
(\cref{sec:four,sec:three,sec:two}). \Cref{sec:computer} describes these
computations. All code is in the supplement, uses only the Python standard
library, and runs in seconds.

\subsection{Organization}
\Cref{sec:tables} sets up the problem. \Cref{sec:constructions} gives the two
constructions. \Cref{sec:tests} proves the range $N\le(k-1)^2$.
\Cref{sec:structure} collects the properties of a scaled minimizer that are
used later. \Cref{sec:many,sec:four,sec:three,sec:two} treat $k\ge5$, $k=4$,
$k=3$ and $k=2$. \Cref{sec:proof} assembles the proof of \cref{thm:main}.
\Cref{sec:computer} describes the computer checks. \Cref{sec:consequences}
records two consequences, for a required logit margin and for the expected loss
of a random minibatch. \Cref{sec:discussion} discusses scope and open problems.

\section{Tables of rows and a standard quadratic program}\label{sec:tables}

Write $[N]=\{1,\dots,N\}$ and let $\Delta_N$ be the set of probability vectors
on $[N]$. For $p\in\mathbb R^N$ and $S\subseteq[N]$ put $p(S)=\sum_{i\in S}p_i$.
Let $\one_S$ be the indicator vector of $S$ and $e_i=\one_{\{i\}}$.

\begin{definition}\label{def:tables}
Fix $2\le k\le N$. A \emph{strict row} is a pair $(p,S)$ with $p\in\Delta_N$,
$p_i>0$ for all $i$, $|S|=k$, and $p_i>p_j$ whenever $i\in S$ and $j\notin S$.
A \emph{closed row} is a pair $(p,S)$ with $p\in\Delta_N$, $|S|=k$, and
$p_i\ge p_j$ whenever $i\in S$ and $j\notin S$. A \emph{batch} is a finite
sequence $(p^t,S^t)_{t=1}^T$ of rows. For a batch put
\[
 x_i=\frac1T\#\{t:i\in S^t\},\qquad P_i=\frac1T\sum_{t=1}^Tp^t_i,\qquad
 C=\sum_{i=1}^N x_iP_i,\qquad L=\frac NkC .
\]
\end{definition}

The number $x_i$ is the fraction of tokens that select expert $i$, and
$\sum_ix_i=k$. With $f_i=x_i/k$, the fraction of all $kT$ selections that go to
$i$, we get $L=N\sum_if_iP_i$, which is \eqref{eq:switch}. A strict row is what
a softmax router with logits $\log p_i$ and top-$k$ selection produces when there
are no ties. So the infimum over batches of strict rows is the infimum of the
loss over all router outputs, with no constraint on how the probabilities arise.
We drop the usual loss coefficient. If $k=N$, then $x_i=1$ for all $i$ and
$C=1$, so \eqref{eq:main} holds trivially ($M=K=1$). From now on, whenever it
matters, $k<N$.

\subsection{Atoms}
For $G\subseteq[N]$ nonempty let $u_G=\one_G/|G|$ be the uniform distribution
on $G$. The \emph{atoms} are the following closed rows.
\begin{itemize}
\item \emph{Vertex atoms} $\vtx_{S,i}=(e_i,S)$ with $|S|=k$ and $i\in S$. The
label $i$ is the \emph{host} and the $k-1$ labels of $S\setminus\{i\}$ are the
\emph{fillers}.
\item \emph{Diffuse atoms} $\dif_{S,B}=(u_{S\cup B},S)$ with $|S|=k$ and
$\emptyset\ne B\subseteq[N]\setminus S$. The labels of $B$ are the
\emph{padding}.
\end{itemize}
Let $\cA$ be the finite set of atoms. For an atom $a$ write $(p_a,S_a)$.

\begin{lemma}[Decomposition of a closed row]\label{lem:decomp}
Every closed row $(p,S)$ is a convex combination of atoms with selected set
$S$: there are weights $\lambda_a\ge0$ on the atoms $a$ with $S_a=S$ such that
$\sum_a\lambda_a=1$ and $\sum_a\lambda_ap_a=p$.
\end{lemma}

\begin{proof}
This is the telescoping argument of Liu et al.\
\cite[Appendix~A, eq.~(16)]{liu2027dead}, written for $k\ge1$. List the labels
as $\sigma(1),\dots,\sigma(N)$ so that $p_{\sigma(1)}\ge\dots\ge
p_{\sigma(N)}$ and $S=\{\sigma(1),\dots,\sigma(k)\}$. This is possible because
$p_i\ge p_j$ for $i\in S$, $j\notin S$. Put $p_{(j)}=p_{\sigma(j)}$,
$p_{(N+1)}=0$ and $G_j=\{\sigma(1),\dots,\sigma(j)\}$. Then
\[
 p=\sum_{j=1}^N j\bigl(p_{(j)}-p_{(j+1)}\bigr)\,u_{G_j}.
\]
Indeed, the coordinate $\sigma(i)$ of the right side is
$\sum_{j\ge i}(p_{(j)}-p_{(j+1)})=p_{(i)}$. The weights are nonnegative and
sum to $\sum_jp_{(j)}=1$. For $j\le k$, $u_{G_j}$ is the average of the
vertex atoms $\vtx_{S,\sigma(l)}$, $l\le j$. For $j>k$, $u_{G_j}$ is the
diffuse atom with padding $\{\sigma(k+1),\dots,\sigma(j)\}$.
\end{proof}

\begin{lemma}[Strict perturbation]\label{lem:strict}
Let $(p,S)$ be a closed row and $0<\delta\le1$. Put
$q_S=(\one+\one_S)/(N+k)$. Then $((1-\delta)p+\delta q_S,S)$ is a strict row.
\end{lemma}

\begin{proof}
The vector $q_S$ is positive and sums to one. For $i\in S$ and $j\notin S$ the
difference of the two coordinates is $(1-\delta)(p_i-p_j)+\delta/(N+k)>0$.
\end{proof}

\subsection{The quadratic program}\label{sec:qp}
For a vector $\mu\in\mathbb R_{\ge0}^{\cA}$ put
\[
 |\mu|=\sum_a\mu_a,\quad x(\mu)=\sum_a\mu_a\one_{S_a},\quad
 P(\mu)=\sum_a\mu_ap_a,\quad C(\mu)=x(\mu)^\top P(\mu).
\]
Then $C(\mu)=\mu^\top\bC\mu$ with the symmetric matrix
$\bC_{ab}=\frac12(\one_{S_a}^\top p_b+\one_{S_b}^\top p_a)$, which has
nonnegative entries. Let $\Delta(\cA)$ be the simplex of probability vectors on
$\cA$. Minimizing $\nu^\top\bC\nu$ over $\Delta(\cA)$ is a standard quadratic
program \cite{bomze1998standard}. Put
\[
 c_*=\min_{\nu\in\Delta(\cA)}C(\nu),\qquad J=1/c_* .
\]

\begin{proposition}\label{prop:stqp}
The infimum of $C$ over all batches of strict rows equals $c_*$. The same is
true for finite families of strict rows with arbitrary positive weights that
sum to one. Moreover $c_*\ge k/(N|\cA|)>0$.
\end{proposition}

\begin{proof}
Given a weighted family of strict rows, decompose each row by
\cref{lem:decomp} and average the weights over the rows. This gives $\nu\in\Delta(\cA)$ with
$x(\nu)=x$ and $P(\nu)=P$, because every atom used for row $t$ has selected set
$S^t$. Hence $C\ge c_*$. Conversely let $\nu$ be a minimizer, which exists by
compactness. Choose rational $\nu^{(n)}\in\Delta(\cA)$ with the same support
and $\nu^{(n)}\to\nu$. With a common denominator $T_n$, list each atom $a$
exactly $T_n\nu^{(n)}_a$ times and replace each listed row by its strict
perturbation from \cref{lem:strict} with $\delta=1/n$. The value of $C$ for
this batch is a polynomial in the weights and in the row entries, so it tends
to $C(\nu)=c_*$. For the lower bound on $c_*$, every entry of $\bC$ is
nonnegative and $\bC_{aa}=p_a(S_a)\ge k/N$. Hence $C(\nu)\ge(k/N)\sum_a\nu_a^2
\ge k/(N|\cA|)$.
\end{proof}

So $\inf L=(N/k)c_*$, and \cref{thm:main} states that $c_*=1/R$, that is,
$J=R$.

\begin{lemma}[First-order conditions {\cite{bomze1998standard}}]\label{lem:kkt}
Let $\nu$ minimize $C$ on $\Delta(\cA)$ and let $\rho>0$. Put $\mu=\rho\nu$,
$x=x(\mu)$ and $P=P(\mu)$. Then for every atom $a$,
\[
 P(S_a)+x^\top p_a\ \ge\ \gamma:=2\rho c_*,
\]
with equality whenever $\mu_a>0$.
\end{lemma}

\begin{proof}
For $a\in\cA$ the one-sided derivative of $C$ at $\nu$ in the direction
$e_a-\nu$ is $2(\bC\nu)_a-2\nu^\top\bC\nu\ge0$, and
$2(\bC\nu)_a=P(\nu)(S_a)+x(\nu)^\top p_a$. The $\nu$-weighted average of
$2(\bC\nu)_a$ is $2c_*$, so equality holds on the support. Multiply by $\rho$.
\end{proof}

\section{Two constructions and the crossover}\label{sec:constructions}

\begin{proposition}\label{prop:upper}
For $2\le k<N$ we have $c_*\le 1/M$ and $c_*\le1/K$. Hence $c_*\le 1/R$ and
$J\ge R$.
\end{proposition}

\begin{proof}
\emph{Vertex pattern.} Let $F=\{1,\dots,k-1\}$. Give weight $1/M$ to each of
the $M$ vertex atoms $\vtx_{F\cup\{i\},i}$, $k\le i\le N$. Then $x_j=1$ and
$P_j=0$ for $j\in F$, and $x_i=P_i=1/M$ for $i\ge k$. So $C=M\cdot M^{-2}=1/M$.

\emph{Diffuse pattern} \cite[eq.~(52)]{tao2026olmocore}. Let $A=\fl{(N+k)/2}$.
Then $k\le A\le N-1$, because $k\le N$ and $k<N$. Put $\mathcal{E}=\{1,\dots,A\}$
and $B=[N]\setminus\mathcal{E}\ne\emptyset$. For $t=1,\dots,A$ let $S_t$ consist of
the $k$ labels $t,t+1,\dots,t+k-1$ taken modulo $A$ in $\mathcal{E}$. Give
weight $1/A$ to each diffuse atom $\dif_{S_t,B}$. Each label of $\mathcal{E}$
lies in exactly $k$ of the sets $S_t$, so $x_i=k/A$ and $P_i=k/[A(N-A+k)]$
for $i\in\mathcal{E}$, while $x_j=0$ for $j\in B$. Hence
$C=k^2/[A(N+k-A)]=k^2/\fl{(N+k)^2/4}=1/K$, since
$\fl{(N+k)/2}\lceil(N+k)/2\rceil=\fl{(N+k)^2/4}$.
\end{proof}

By \cref{prop:stqp} and \cref{lem:strict}, strict batches approach both values.

\begin{lemma}[Crossover]\label{lem:crossover}
For all $N\ge k\ge1$,
\[
 (N+k)^2-4k^2M=(N-k)(N-N_0).
\]
Consequently $R=M$ if $k\le N\le N_0$ and $R=K$ if $N\ge N_0$. If $k<N<N_0$
then $K<M$, and if $N>N_0$ and $k\ge2$, then $K>M$. At $N=k$ we have
$K=M=1$.
\end{lemma}

\begin{proof}
Both sides equal $N^2-(4k^2-2k)N+4k^3-3k^2$. If $N\le N_0$ the right side is at
most zero, so $\fl{(N+k)^2/4}\le k^2M$ and $K\le M$, with strict inequality
when $k<N<N_0$. If $N\ge N_0$ the integer $k^2M$ is at most $(N+k)^2/4$, so
$K\ge M$. If $N>N_0$ the right side is at least $N_0+1-k=(2k-1)^2$, which is at
least $4$ because $k\ge2$. Then $(N+k)^2/4\ge k^2M+1$, and so
$\fl{(N+k)^2/4}\ge k^2M+1$. At $N=k$, $M=1$ and $\fl{(2k)^2/4}=k^2$.
\end{proof}

The condition $k\ge2$ in the last strict inequality is needed: for $(N,k)=(2,1)$
we have $N_0=1$ and $K=M=2$.

For later use we record the growth of $K$ above $N_0$. Write
$N=N_0+\Delta$ with an integer $\Delta\ge0$. Then $N+k=2k(2k-1)+\Delta$, so
$\fl{(N+k)^2/4}=k^2(2k-1)^2+\fl{(2k^2-k)\Delta+\Delta^2/4}$ and $K(N_0)=(2k-1)^2
=M(N_0)$. Hence
\begin{align}
 K(N_0+\Delta)-K(N_0)&\ge(2-1/k)\Delta,\label{eq:Kgrowth1}\\
 K(N_0+\Delta)-K(N_0)&\ge2\Delta-1.\label{eq:Kgrowth2}
\end{align}
The first holds because $(2k^2-k)\Delta$ is an integer. The second holds
because $(2k^2-k)\Delta+\Delta^2/4=2k^2\Delta-k^2+(\Delta-2k)^2/4$ and
$2k^2\Delta-k^2$ is an integer.

\section{Two global tests}\label{sec:tests}

\begin{proposition}\label{prop:tests}
Let $2\le k<N$. Suppose that
\begin{align}
 4k^2M^2&\ge N(2M+k-1)^2,\tag{T1}\label{eq:T1}\\
 \text{or}\quad M^2(2k+1-N)&\ge(2M-1)(k+1).\tag{T2}\label{eq:T2}
\end{align}
Then $c_*=1/M=1/R$.
\end{proposition}

\begin{proof}
Let $\nu\in\Delta(\cA)$. Let $z$ be the total weight of vertex atoms and
$b=1-z$. For a label $i$ let $a_i$ be the weight of vertex atoms with host $i$,
$h_i$ the weight of vertex atoms with filler $i$, and $r_i$ the weight of
diffuse atoms that select $i$. Then $x_i=a_i+h_i+r_i\le1$, $\sum_ia_i=z$,
$\sum_ih_i=(k-1)z$ and $\sum_ir_i=kb$. In ratios below, $0/0=0$.

\emph{Test \eqref{eq:T1}.} A diffuse atom gives probability at least $1/N$ to
each selected label, so $P_i\ge a_i+r_i/N$. Also
$(a_i+r_i)(a_i+r_i/N)\ge(a_i+r_i/\sqrt N)^2$ by the inequality of arithmetic
and geometric means. By the Cauchy--Schwarz inequality,
\[
 \Bigl(z+\frac{kb}{\sqrt N}\Bigr)^2\le
 \Bigl(\sum_i\sqrt{(a_i+r_i)(a_i+r_i/N)}\Bigr)^2
 \le\sum_ix_iP_i\cdot\sum_i\frac{a_i+r_i}{x_i}.
\]
Since $x_i\le1$, $(a_i+r_i)/x_i=1-h_i/x_i\le1-h_i$, so the last sum is at most
$N-(k-1)z=M+(k-1)b$. With $\beta=k/\sqrt N-1$ this gives
$C(\nu)\ge(1+\beta b)^2/(M+(k-1)b)$. Now \eqref{eq:T1} is equivalent to
$2M\beta\ge k-1$, and then $\beta>0$ and
$M(1+\beta b)^2\ge M+2M\beta b\ge M+(k-1)b$. So $C(\nu)\ge1/M$.

\emph{Test \eqref{eq:T2}.} As above $a_i/x_i\le1-h_i-r_i$, so
$\sum_ia_i/x_i\le N-(k-1)z-kb=M-b$, and $M-b>0$ because $M\ge2$. The vertex
atoms contribute $\sum_ia_ix_i\ge z^2/(M-b)=(1-b)^2/(M-b)$ to $C(\nu)$. A
diffuse atom $\dif_{S,B}$ with $g=k+|B|$ labels contributes
$x^\top u_{S\cup B}=g^{-1}\sum_{a'}\nu_{a'}|S_{a'}\cap(S\cup B)|$, and each
intersection has at least $k+g-N$ elements. So its contribution is at least
$1-(N-k)/g\ge\theta:=1-(N-k)/(k+1)$. Hence $C(\nu)\ge\varphi(b)+\theta b$ with
$\varphi(b)=(1-b)^2/(M-b)$. Writing $\varphi=w-2(M-1)+(M-1)^2/w$ with $w=M-b$
shows that $\varphi$ is convex, so $\varphi(b)\ge 1/M-b(2M-1)/M^2$. Now
\eqref{eq:T2} is equivalent to $\theta\ge(2M-1)/M^2$, and $C(\nu)\ge1/M$
follows. In both cases $c_*\ge1/M\ge1/R\ge c_*$ by \cref{prop:upper}.
\end{proof}

\begin{lemma}\label{lem:easyrange}
Let $2\le k<N$ with $N\le(k-1)^2$. If $N\ge25$, then \eqref{eq:T1} or
\eqref{eq:T2} holds. If $N\le24$, the same is true by direct integer
comparison \textup{(}$188$ pairs, \cref{sec:computer}\textup{)}. Moreover
\eqref{eq:T1} or \eqref{eq:T2} holds for $(N,k)\in\{(4,3),(5,3)\}$ and for
$k=4$, $5\le N\le11$.
\end{lemma}

\begin{proof}
Let $N\ge25$ and $k\ge1+\sqrt N$, and write \eqref{eq:T1} as
$2(k/\sqrt N-1)\ge(k-1)/M$. If $M\ge N/2$, it suffices that $k/\sqrt N-1\ge
(k-1)/N$, which is equivalent to $k(\sqrt N-1)\ge N-1$, that is,
$k\ge\sqrt N+1$. If $\sqrt N\le M<N/2$, then $k>N/2+1\ge2\sqrt N$ because
$N\ge12$. So $2(k/\sqrt N-1)\ge k/\sqrt N\ge k/M\ge(k-1)/M$. If $2\le
M<\sqrt N$, then $N-k=M-1<\sqrt N-1$ and $k+1>N-\sqrt N+2$, so
\[
 1-\frac{N-k}{k+1}\ge1-\frac{\sqrt N-1}{N-\sqrt N+2}\ge1-\frac1{\sqrt N-1}\ge
 \frac34\ge\frac{2M-1}{M^2},
\]
because $(2M-1)/M^2$ decreases in $M\ge1$. This is \eqref{eq:T2}. The finite
cases are integer comparisons.
\end{proof}

\section{Structure of a scaled minimizer}\label{sec:structure}

\subsection{A normalized minimizer}

\begin{lemma}\label{lem:fillers}
There is a minimizer $\nu_*$ of $C$ on $\Delta(\cA)$ with the following
property. Order the labels as $\pi(1),\dots,\pi(N)$ so that
$P(\nu_*)_{\pi(1)}\le\dots\le P(\nu_*)_{\pi(N)}$, breaking ties in a fixed
way. Then for every vertex atom $\vtx_{S,i}$ with positive weight,
$S\setminus\{i\}$ consists of the first $k-1$ labels of this order other
than $i$.
\end{lemma}

\begin{proof}
Let $\nu$ be any minimizer and order the labels by $P(\nu)$, breaking ties in a
fixed way. Move the weight of each vertex atom $\vtx_{S,i}$ to $\vtx_{S',i}$,
where $S'\setminus\{i\}$ is the set of the first $k-1$ labels other than $i$.
The probability vectors do not change, so $P$ does not change. The vector $x$
changes by a sum of terms $\nu_a(\one_{S'}-\one_S)$, and
$(\one_{S'}-\one_S)^\top P=P(S'\setminus\{i\})-P(S\setminus\{i\})\le0$. So $C$
does not increase, the new vector is again a minimizer, and its $P$ is the same,
so the ordering is still valid.
\end{proof}

From now on $\nu_*$ and $\pi$ are as in \cref{lem:fillers}, and
$F=\{\pi(1),\dots,\pi(k-1)\}$. Every vertex atom in the support contains $F$:
if its host is not in $F$ its fillers are $F$, and otherwise its selected set
is $F\cup\{\pi(k)\}$.

\subsection{Standing notation}\label{sec:notation}
Fix $\rho$ with $0<\rho\le J$ and put $\mu=\rho\nu_*$. In
\cref{sec:many,sec:four,sec:three} we take $\rho=J$; in \cref{sec:two} we take
$\rho=R$, which is allowed by \cref{prop:upper}. All of the following refer to
$\mu$:
\begin{itemize}
\item $x=x(\mu)$, $P=P(\mu)$, and $z$ is the total weight of vertex atoms;
\item $a_i$, $h_i$, $r_i$ are the weights of vertex atoms with host $i$, of
vertex atoms with filler $i$, and of diffuse atoms that select $i$; thus
$x_i=a_i+h_i+r_i$, $\sum_ia_i=z$, $\sum_ih_i=(k-1)z$, $\sum_ir_i=k(\rho-z)$;
\item a label $i$ is \emph{high} if $x_i>2$ and \emph{low} otherwise; $\cH$ and
$\cD$ are the sets of high and low labels, $H=|\cH|$ and $D=|\cD|=N-H$;
\item $y_j=1-x_j/2\in[0,1]$ for $j\in\cD$, $Y=\sum_{j\in\cD}y_j^2\in[0,D]$,
$W=k+Y$, $U=W/k^2$ and $m_*=k+D$.
\end{itemize}
We also use the function $\Phi(\mu)=2|\mu|-C(\mu)$. Since $C$ is homogeneous of
degree two,
\begin{equation}\label{eq:phi}
 \Phi(\rho\nu_*)=2\rho-\rho^2c_*=2\rho-\rho^2/J .
\end{equation}
For $\rho=J$ this is $\Phi(J\nu_*)=J$. For $\rho=R\le J$ it is at least $R$,
and $\Phi(R\nu_*)\le R$ implies $c_*\ge1/R$. So in both cases it suffices to
prove $\Phi(\mu)\le R$.

\Cref{tab:symbols} lists the symbols used in
\cref{sec:structure,sec:many,sec:four,sec:three,sec:two} and the place where
each is defined. A few letters, such as $\beta$, $\delta$, $\theta$ and
$\zeta$, also have local meanings inside single proofs.

\begin{table}[t]
\caption{Symbols used in \cref{sec:structure,sec:many,sec:four,sec:three,sec:two}.}
\label{tab:symbols}
\small
\begin{tabular}{@{}lp{17pc}l@{}}
\toprule
symbol & meaning & defined in\\
\midrule
$c_*$, $J$ & minimum of $C$ on $\Delta(\cA)$, and $J=1/c_*$ & \cref{sec:qp}\\
$\nu_*$, $\pi$, $F$ & normalized minimizer, order of the labels by $P$,
the first $k-1$ labels in this order & \cref{lem:fillers}\\
$\rho$, $\mu$ & scale factor, and $\mu=\rho\nu_*$ & \cref{sec:notation}\\
$x$, $P$, $z$ & $x(\mu)$, $P(\mu)$, total weight of vertex atoms in $\mu$
& \cref{sec:notation}\\
$a_i$, $h_i$, $r_i$ & weight of vertex atoms with host $i$, of vertex atoms
with filler $i$, of diffuse atoms that select $i$ & \cref{sec:notation}\\
$\cH$, $\cD$, $H$, $D$ & high labels ($x_i>2$), low labels, and their
numbers & \cref{sec:notation}\\
$y_j$, $Y$ & $1-x_j/2$ for $j\in\cD$, and $\sum_{j\in\cD}y_j^2$
& \cref{sec:notation}\\
$W$, $U$, $m_*$ & $k+Y$, $W/k^2$, $k+D$ & \cref{sec:notation}\\
$\Phi$ & $\Phi(\mu)=2|\mu|-C(\mu)$ & \eqref{eq:phi}\\
$\kappa_d(i)$, $\kappa_i$ & share of the cost of a diffuse atom charged to a
selected label, and its least value & \cref{sec:split}\\
$G_i$ & gain of label $i$ & \cref{lem:gain}\\
$M_\sigma$ & upper bound for $k+\sum_{j\in B}y_j$, $B\subseteq\cD$
& \cref{lem:high}\\
$s$, $c(s)$, $\lambda$ & $kz/(2M_\sigma)$, $1-\pp{1-s}^2$, $Uc(s)/z$
& \cref{lem:penalty}\\
$V(q,\eta)$ & one-label maximum; the letters $q$ and $v$ denote its first
argument & \eqref{eq:V}\\
$\eta$ & multiplier of the host weight, used as the second argument of $V$
& \cref{lem:low}\\
$\epsilon$ & the same multiplier when $k=2$ & \cref{lem:rect2}\\
$Q(s)$, $\ell$ & coefficient of the high labels and bound for the low
labels when $s\le1$ & \cref{lem:compact}\\
$H'$, $e$, $\tau$, $\ell'$ & the same data when $s\ge1$
& \cref{lem:halfline}\\
$E_b(Y)$ & bound for the diffuse role when $k=3$ & \cref{sec:three}\\
$\beta$ & coefficient $2(1+b)/3$ of a low selected label when $k=3$
& \cref{lem:bound3}\\
$u(t)$, $w(t)$ & $u(t)=2\kappa_i$ and $w(t)=1-u(t)/2$ when $k=2$ and
$t=x_i$ & \eqref{eq:gain2}\\
$M_1$, $c$, $Q$, $\Theta$ & data of the rectangle bounds when $k=2$
& \cref{lem:rect2}\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:basic}
In the notation above:
\begin{enumerate}
\item If $a_i>0$, then $x_i\le2-a_i$. Hence $a_i\le1$ for all $i$, and hosts
are low.
\item If $j$ is padding of a diffuse atom $d$ with $\mu_d>0$, then
$x_j\le x^\top p_d<2$. Hence padding labels are low.
\item $x_i\le\rho$ for all $i$, and $\sum_ix_i=k\rho$. If $H<k$, then
$(k-H)\rho\le2D$.
\item $x_i\ge z$ for $i\in F$, and $z\le D$. If $H<k-1$, then $z\le2$.
\item If $z>2$, then $F\subseteq\cH$, the fillers of every vertex atom in the
support are exactly $F$, $h_i=z$ for $i\in F$, and $h_i=0$ for $i\notin F$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{lem:kkt}, $P(S_a)+x^\top p_a=\gamma=2\rho/J\le2$ for every atom $a$
with $\mu_a>0$.

(1) Let $\vtx_{S,i}$ have positive weight. Then $x_i=\gamma-P(S)\le2-P_i$, and
$P_i\ge a_i$ because each vertex atom with host $i$ puts probability one on
$i$. As $a_i\le x_i$, we get $2a_i\le2$.

(2) Let $d=\dif_{S,B}$, $G=S\cup B$, $g=|G|$ and $j\in B$. If $|B|\ge2$, the
diffuse atom $d'=\dif_{S,B\setminus\{j\}}$ satisfies $P(S)+x^\top p_{d'}\ge
\gamma=P(S)+x^\top p_d$ by \cref{lem:kkt}. If $B=\{j\}$, the same inequality
with $p_{d'}=u_S$ follows by averaging \cref{lem:kkt} over the vertex atoms
$\vtx_{S,i}$, $i\in S$. In both cases $(x(G)-x_j)/(g-1)\ge x(G)/g$, that is,
$x_j\le x(G)/g=x^\top p_d$. Finally $x^\top p_d=\gamma-P(S)<2$ because
$P(S)\ge\mu_dk/g>0$.

(3) Each atom selects $i$ at most once, so $x_i\le|\mu|=\rho$. Each atom
selects $k$ labels. If $H<k$, then $k\rho=\sum_ix_i\le H\rho+2D$.

(4) Every vertex atom contains $F$, so $x_i\ge z$ on $F$. Hosts are low and
$a_i\le1$, so $z=\sum_{i\in\cD}a_i\le D$. If $H<k-1$, some label of $F$ is
low, and then $z\le x_i\le2$.

(5) If $z>2$, all of $F$ is high by (4), so no host lies in $F$ by (1). Hence
the fillers of every vertex atom are $F$.
\end{proof}

\subsection{Splitting the objective over labels}\label{sec:split}
For a diffuse atom $d=\dif_{S,B}$ and $i\in S$ put
\[
 \kappa_d(i)=\frac{x_i+x(B)/k}{k+|B|}.
\]
Then $x^\top p_d=\sum_{i\in S}\kappa_d(i)$: the padding cost is split equally
among the $k$ selected labels.

\begin{lemma}[Gains]\label{lem:gain}
$\Phi(\mu)=\sum_iG_i$, where
\[
 G_i=a_i(2-x_i)+\sum_{d\ni i}\mu_d\Bigl(\frac2k-\kappa_d(i)\Bigr),
\]
the sum running over diffuse atoms $d$ with $i\in S_d$. For every label $i$ put
\[
 \kappa_i=\min_{B\subseteq\cD}\frac{x_i+x(B)/k}{k+|B|},
\]
the minimum over all subsets of $\cD$, including the empty set. Then
$\kappa_i\ge x_i/m_*$ and $G_i\le a_i(2-x_i)+r_i(2/k-\kappa_i)$.
\end{lemma}

\begin{proof}
A vertex atom contributes $2$ to $2|\mu|$ and $x_{\mathrm{host}}$ to
$C(\mu)=\sum_a\mu_ax^\top p_a$. A diffuse atom contributes $2=k\cdot(2/k)$ and
$\sum_{i\in S}\kappa_d(i)$. The padding of an atom in the support is a subset
of $\cD$ by \cref{lem:basic}(2), so $\kappa_d(i)\ge\kappa_i$. Finally
$k+|B|\le m_*$.
\end{proof}

We call $G_i$ the \emph{gain} of label $i$. Fillers have no gain, but they raise
$x$ and so the cost of other atoms.

\begin{lemma}[High labels]\label{lem:high}
Let $i\in\cH$. Then $a_i=0$. Let $M_\sigma\ge k+\sum_{j\in B}y_j$ for every
$B\subseteq\cD$; for example $M_\sigma=m_*$. Then
\[
 G_i\le U\Bigl(1-\frac{kh_i}{2M_\sigma}\Bigr)_+^2 .
\]
\end{lemma}

\begin{proof}
Hosts are low, so $a_i=0$ and $x_i=h_i+r_i$. Let $B$ attain $\kappa_i$, and put
$m=k+|B|$, $w=x(B)$ and $\sigma=m-w/2=k+\sum_{j\in B}y_j$. By
\cref{lem:gain},
\[
 G_i\le r_i\Bigl(\frac2k-\frac{r_i+h_i+w/k}{m}\Bigr)
 \le\max_{r\ge0}r\Bigl(\frac2k-\frac{r+h_i+w/k}{m}\Bigr)
 =\frac{(\sigma-kh_i/2)_+^2}{k^2m}.
\]
By Cauchy--Schwarz applied to $k$ ones and the numbers $y_j$, $j\in B$,
$\sigma^2\le m(k+\sum_{j\in B}y_j^2)\le mW$. Hence the right side is at most
$U(1-kh_i/(2\sigma))_+^2\le U(1-kh_i/(2M_\sigma))_+^2$.
\end{proof}

\begin{lemma}[Filler penalty]\label{lem:penalty}
Let $M_\sigma$ be as in \cref{lem:high}. Put $s=kz/(2M_\sigma)$,
$c(s)=1-\pp{1-s}^2$ and $\lambda=Uc(s)/z$ \textup{(}$\lambda=0$ if
$z=0$\textup{)}. Then $\lambda\le W/(kM_\sigma)$ and
\[
 \sum_{i\in\cH}G_i\le W\cdot\frac{\pp{H-(k-1)c(s)}}{k^2}
 +\lambda\sum_{j\in\cD}h_j .
\]
\end{lemma}

\begin{proof}
The function $h\mapsto(1-kh/(2M_\sigma))_+^2$ is convex, equals $1$ at $h=0$
and $\pp{1-s}^2=1-c(s)$ at $h=z$. Since $0\le h_i\le z$, it is at most
$1-c(s)h_i/z$ on $[0,z]$. Summing \cref{lem:high} over $\cH$ and using
$\sum_{i\in\cH}h_i=(k-1)z-\sum_{j\in\cD}h_j$ gives
$\sum_{\cH}G_i\le U(H-(k-1)c(s))+\lambda\sum_{\cD}h_j$. Replace the first
term by its positive part. Finally $c(s)\le2s=kz/M_\sigma$ and $U=W/k^2$.
\end{proof}

When $M_\sigma=m_*$ we have $W\le m_*$, so $\lambda\le1/k$.

\subsection{Low labels}
For real $q<4$ and $\eta\ge0$ put
\begin{equation}\label{eq:V}
 V(q,\eta)=\max_{0\le t\le2}\bigl\{t(2-t-\eta)+q(1-t/2)^2\bigr\}.
\end{equation}

\begin{lemma}\label{lem:V}
Let $\eta\ge0$.
\begin{enumerate}
\item For $q<4$, $V(q,\eta)=q+(2-\eta-q)_+^2/(4-q)$. For $q\le2-\eta$ this is
$((2-\eta)^2+2\eta q)/(4-q)$, and it is less than $2-\eta$ if $q<2-\eta$. For
$q\ge2-\eta$, $V(q,\eta)=q$. In particular $V(q,0)=4/(4-q)$ for $q\le2$.
\item $V(\cdot,\eta)$ is convex, nondecreasing and $1$-Lipschitz, and
$V(q,\eta)\ge q$.
\item If $r\ge2-\eta$, then $V(r,\eta)=r$. If $0<r<2-\eta$, then
$v=(4r-(2-\eta)^2)/(r+2\eta)$ satisfies $V(v,\eta)=r$.
\end{enumerate}
\end{lemma}

\begin{proof}
The function in \eqref{eq:V} is $g(t)=(q/4-1)t^2+(2-\eta-q)t+q$. For $q<4$ it
is concave with maximizer $t^*=2(2-\eta-q)/(4-q)\le2$. If $q\le2-\eta$, then
$t^*\ge0$ and $V=g(t^*)$, which gives the formula. If $q\ge2-\eta$, then $g$ is
nonincreasing on $[0,2]$ and $V=g(0)=q$. For $q<2-\eta$,
$V-(2-\eta)=-(2-\eta-q)(2+\eta)/(4-q)<0$. Part (2) holds because $V$ is a
maximum of affine functions of $q$ with slopes $(1-t/2)^2\in[0,1]$, and $t=0$
gives $V\ge q$. For (3), solve $((2-\eta)^2+2\eta v)/(4-v)=r$; the solution is
less than $2-\eta$ because $V(\cdot,\eta)$ is increasing there and
$V(2-\eta,\eta)=2-\eta$.
\end{proof}

\begin{lemma}[Low labels]\label{lem:low}
Let $j\in\cD$, $t=x_j$, $q\ge0$, $\eta\ge0$ and $0\le\lambda\le2/k$. Then
\[
 G_j-\eta a_j+\lambda h_j+q(1-t/2)^2\le\max\{V(q,\eta),\,4/k\}.
\]
If moreover $m_*\ge2k$ and $\lambda\le1/k$, the term $4/k$ may be replaced by
$4/k-4/m_*$.
\end{lemma}

\begin{proof}
By \cref{lem:gain}, $G_j\le a_j(2-t)+r_j(2/k-t/m_*)\le a_j(2-t)+2r_j/k$. The
left side is therefore at most a linear function of $(a_j,h_j,r_j)$ plus
$q(1-t/2)^2$, and $a_j+h_j+r_j=t$. So it is at most the largest value obtained
by giving all of $t$ to one role. The host role gives $t(2-t-\eta)+q(1-t/2)^2
\le V(q,\eta)$. The two other roles give at most $(2/k)t+q(1-t/2)^2$, a convex
function of $t$ with maximum $\max\{q,4/k\}$ on $[0,2]$, and $q\le V$. In the
second case the other roles give at most
$t(2/k-t/m_*)+q(1-t/2)^2$, because $\lambda\le1/k\le2/k-t/m_*$. If this
function is convex its maximum is at an endpoint. If it is concave, its
derivative at $t=2$ is $2/k-4/m_*\ge0$, so it is nondecreasing. In both cases
the maximum is $\max\{q,4/k-4/m_*\}$.
\end{proof}

\section{Many selections: \texorpdfstring{$k\ge5$}{k>=5}}\label{sec:many}

In this section and the next two, $\rho=J$, so $\Phi(\mu)=J$ and we must show
$J\le R$.

\begin{proposition}[Large $H$ or large $N$]\label{prop:reduction}
Let $k\ge4$. If $H\ge2k^2$ or $N\ge4k^2$, then $J\le K\le R$.
\end{proposition}

\begin{proof}
Put $q=H/k^2$. By \cref{lem:high}, since the factor
$\pp{1-kh_i/(2M_\sigma)}^2$ there is at most one, $\sum_{\cH}G_i\le HU=kq+qY$.
By \cref{lem:low} with $\eta=\lambda=0$ and since
$V(q,0)\ge V(0,0)=1\ge4/k$,
\[
 J\le kq+\sum_{j\in\cD}\bigl(G_j+qy_j^2\bigr)\le kq+DV(q,0).
\]
If $q\ge2$, then $V(q,0)=q$ and $J\le H(N+k-H)/k^2\le K$, because $H(N+k-H)$ is
an integer at most $(N+k)^2/4$. If $q<2$ and $N\ge4k^2$, consider
$\psi(q)=kq+(N-k^2q)\cdot4/(4-q)$ on $[0,2]$. Its derivative is
$k+4(N-4k^2)/(4-q)^2\ge0$, so $J\le\psi(2)$, which is the value at $H=2k^2$ of
$H(N+k-H)/k^2\le K$.
\end{proof}

\begin{lemma}[Compact range]\label{lem:compact}
Let $k\ge3$, put $s=kz/(2m_*)$ and suppose $0\le s\le1$. Let
$Q(s)=\pp{H-(k-1)s(2-s)}/k^2$ and let $\ell=4/k-4/m_*$ if $m_*\ge2k$ and
$\ell=4/k$ otherwise. Then for every $\eta\ge0$,
\[
 J\le F_\eta(s):=kQ(s)+\eta z+D\max\{V(Q(s),\eta),\ell\},\qquad
 z=2m_*s/k .
\]
For fixed $\eta$ the function $F_\eta$ is convex on $[0,1]$.
\end{lemma}

\begin{proof}
Apply \cref{lem:penalty} with $M_\sigma=m_*$; then $c(s)=s(2-s)$ and
$\lambda\le1/k$. So $\sum_{\cH}G_i\le kQ+QY+\lambda\sum_{\cD}h_j$. Since hosts
are low, $\sum_{\cD}a_j=z$. Hence
\[
 J\le kQ+\eta z+\sum_{j\in\cD}\bigl(G_j-\eta a_j+\lambda h_j+Qy_j^2\bigr),
\]
and \cref{lem:low} with $q=Q$ bounds each summand. The function $Q(s)$ is the
positive part of a convex quadratic, hence convex. By \cref{lem:V}(2),
$V(Q(s),\eta)$ is convex in $s$. The term $\eta z$ is linear in $s$.
\end{proof}

\begin{lemma}[Half-line]\label{lem:halfline}
Let $k\ge3$ and suppose $s=kz/(2m_*)\ge1$. Then $H\ge k-1$. Put $H'=H-k+1$.
Let $e=\tau=0$ if $H'\ge k$. If $H'<k$, let $0\le e\le1$ and
$\tau=eH'/(k-H')$, and assume $\tau\le1$. Put
\[
 q=\frac{H'(1-e)^2+(k-1)\tau^2}{k^2}.
\]
Let $\ell'=4(1+\tau)/k-4/m_*$ if $m_*\ge2k$ and $\ell'=4(1+\tau)/k$
otherwise. Then
\[
 J\le kq+D\max\{V(q,0),\ell'\},\qquad D=M-H'.
\]
Moreover, in this case the scaled minimizer has no low fillers, and every
diffuse atom selects at most $\min(H',k)$ labels of $\cH\setminus F$.
\end{lemma}

\begin{proof}
Here $z\ge2m_*/k>2$, so by \cref{lem:basic}(5) $F\subseteq\cH$, $h_i=z$ on $F$,
and $h_j=0$ off $F$. Thus $H\ge k-1$ and the $H'$ labels of
$\cH\setminus F$ have no filler weight. Write the contribution $2\mu_d$ of a
diffuse atom $d$ to $2|\mu|$ as follows: each selected label of
$\cH\setminus F$ receives $2(1-e)/k$ and each other selected label receives
$2(1+\tau)/k$. If $n\le\min(H',k)$ labels of $\cH\setminus F$ are selected,
the total is $(2/k)(k+(k-n)\tau-ne)\ge2$ when $H'<k$, since
$(k-n)\tau\ge(k-H')\tau=eH'\ge ne$. So $\Phi(\mu)$ is at most the sum of the
modified gains.

For $i\in\cH\setminus F$ the proof of \cref{lem:high}, with $2/k$ replaced by
$2(1-e)/k$ and $h_i=0$, bounds the gain by $((1-e)m-w/2)_+^2/(k^2m)$. Since
$(1-e)m-w/2\le(1-e)(m-w/2)$, this is at most $(1-e)^2U$. For $i\in F$ the
coefficient is $2(1+\tau)/k$ and $h_i=z$, so the gain is at most
$((1+\tau)m-w/2-kz/2)_+^2/(k^2m)$, where again $B$ attains $\kappa_i$,
$m=k+|B|$ and $w=x(B)$. As $kz/2\ge m_*\ge m$ and $\tau\le1$,
\[
 (1+\tau)m-w/2-kz/2\le\tau m-w/2\le\tau(m-w/2),
\]
and the gain is at most $\tau^2U$. In total $\sum_{\cH}\le k^2qU=kq+qY$.

A low label $j$ has no filler weight, so its modified gain is at most
$a_j(2-t)+r_j(2(1+\tau)/k-t/m_*)$ with $t=x_j$. Add $q(1-t/2)^2$. The host role
gives at most $V(q,0)$. If $m_*\ge2k$, the diffuse role gives
$t(2(1+\tau)/k-t/m_*)+q(1-t/2)^2$, which is convex, or concave with derivative
$2(1+\tau)/k-4/m_*\ge0$ at $t=2$; its maximum is $\max\{q,\ell'\}$. If
$m_*<2k$, drop the term $t/m_*$; the function
$2(1+\tau)t/k+q(1-t/2)^2$ is convex with maximum $\max\{q,\ell'\}$. Summing
gives the bound. Finally $D=N-H=M-H'$.
\end{proof}

\begin{theorem}\label{thm:many}
Let $k\ge5$ and $N>(k-1)^2$. Then $J=R$.
\end{theorem}

\begin{proof}
By \cref{prop:reduction} we may assume $H\le2k^2-1$ and $N<4k^2$. By
\cref{prop:upper} it suffices to show $J\le R$.

\emph{Step 1: $H\le k-3$.} By \cref{lem:basic}(3),
$J\le2D/(k-H)\le2N/3\le N-k+1=M$, because $N>(k-1)^2\ge3(k-1)$.

From now on $H\ge k-2$. Note that $D\ge N-k+1\ge k^2-3k+3$ when $H\le k-1$.

\emph{Step 2: $0\le s\le1$.} Use \cref{lem:compact} with $\eta=1/k$. Since
$V(Q,1/k)\ge V(0,1/k)=(1-1/(2k))^2\ge0.81>4/k$, we have
$F_{1/k}(s)=kQ(s)+DV(Q(s),1/k)+2sm_*/k^2$. By convexity it suffices to show
$F_{1/k}(0)\le R$ and $F_{1/k}(1)\le R$. Below, $q$ and $v=V(q,1/k)$ depend on
$H$ only, and we regard $F$ as a function of $N$ with $H$ fixed.

\emph{(a) $s=0$.} Here $q=H/k^2$ and $F_0=kq+(N-H)v$. If $q\ge2-1/k$, then
$v=q$ by \cref{lem:V}(1) and $F_0=H(N+k-H)/k^2\le K$. Otherwise $q<2-1/k$, and
\cref{lem:V}(1) gives $(4-q)v=(2-1/k)^2+2q/k$. Using this relation, a direct
computation gives
\begin{equation}\label{eq:gap0}
 M(N_0)-F_0(N_0)=3k(v-q)\ge0 .
\end{equation}
For $N=N_0+\Delta>N_0$ we have $v<2-1/k$, so by \eqref{eq:Kgrowth1}
$F_0(N)\le M(N_0)+(2-1/k)\Delta\le K(N)$. For $N<N_0$,
$M(N)-F_0(N)=M(N_0)-F_0(N_0)+(N_0-N)(v-1)$, which is nonnegative if $v\ge1$.
If $v<1$ and $H\ge k$, then $F_0\le H/k+D=N-H(1-1/k)\le M$. If $v<1$ and
$H\in\{k-2,k-1\}$, then $q<1/k$ and by monotonicity
\[
 1-v\ge1-V(1/k,1/k)=\frac{3k-3}{4k^2-k}.
\]
Now $M-F_0=D(1-v)-(k-1)(1-H/k)$ and $(k-1)(1-H/k)\le2(k-1)/k$. Since
$D\ge k^2-3k+3$, we get $D(1-v)\ge2(k-1)/k$ because
$3(k^2-3k+3)\ge2(4k-1)$, that is, $3k^2-17k+11\ge0$, which holds for $k\ge5$.

\emph{(b) $s=1$.} Here $q=\pp{H-k+1}/k^2$, $z=2m_*/k$ and
$F_1=kq+Dv+2(k+D)/k^2$. If $H\le k-1$, then $q=0$, $v=(1-1/(2k))^2$ and
\[
 M-F_1=D\Bigl(1-v-\frac2{k^2}\Bigr)+H-k+1-\frac2k
 \ge D\,\frac{4k-9}{4k^2}-1-\frac2k\ge0,
\]
because $D\ge k^2-3k+3$ and $(k^2-3k+3)(4k-9)\ge4k^2+8k$, that is,
$4k^3-25k^2+31k-27\ge0$, which holds for $k\ge5$. If $H\ge k$, then
$1/k^2\le q\le2-1/k$, the relation $(4-q)v=(2-1/k)^2+2q/k$ holds, and with
$H=k^2q+k-1$,
\[
 M-F_1=k(k-1)q+D\Bigl(1-v-\frac2{k^2}\Bigr)-\frac2k .
\]
If $v+2/k^2\le1$, this is at least $(k-1)/k-2/k>0$. Otherwise the difference
grows as $N$ decreases, and at $N_0$ a direct computation gives
\begin{equation}\label{eq:gap1}
 (M-F_1)(N_0)=(4k-1)v-(3k-2)q-8+\frac6k-\frac2{k^2}.
\end{equation}
Taking $t=1/3$ in \eqref{eq:V} gives $v\ge5/9-1/(3k)+25q/36\ge22/45+25q/36$.
Dropping $6/k-2/k^2>0$, the right side of \eqref{eq:gap1} is at least an
affine function of $q$ whose values at $q=0$ and $q=2$ are
$58/45+88(k-5)/45$ and $151/90+68(k-5)/45$. Both exceed one. So
$(M-F_1)(N)\ge1$ for $N\le N_0$. For $N=N_0+\Delta$, the slope of $F_1$ in $N$
is $v+2/k^2\le2-1/k+2/k^2\le2$, and by \eqref{eq:Kgrowth2}
$F_1(N)\le M(N_0)-1+2\Delta\le K(N)$.

\emph{Step 3: $s\ge1$.} Apply \cref{lem:halfline} with $e=1/(6k^2)$ when
$H'<k$. Then $\tau\le(k-1)e<1/(6k)$ and $4(1+\tau)/k\le1\le V(q,0)$, so
$J\le kq+(M-H')V(q,0)$. Also $q<2$: if $H'\ge k$ then $q=H'/k^2\le
(2k^2-k)/k^2$, and if $H'<k$ then $q<1$. So $V(q,0)=4/(4-q)$ and
\[
 J\le\Psi(N):=kq+(M-H')\frac4{4-q}.
\]
If $H'=0$ then $q=0$ and $\Psi=M$. Let $H'>0$ and $\alpha^2=k^2q/H'$. A direct
computation gives
\begin{equation}\label{eq:gaphalf}
 M(N_0)-\Psi(N_0)=\frac q{4-q}\Bigl[4k^2\bigl(\alpha^{-2}-1\bigr)+kq-1\Bigr].
\end{equation}
If $H'\ge k$, then $\alpha=1$ and $kq=H'/k\ge1$. If $H'<k$, then
$(k-1)H'\le k^2(k-H')^2$, so
$\alpha^2\le(1-e)^2+k^2e^2\le1-5/(18k^2)$ and $4k^2(\alpha^{-2}-1)\ge10/9$.
In both cases \eqref{eq:gaphalf} is nonnegative. For $N<N_0$ the slope
$4/(4-q)\ge1$ of $\Psi$ keeps $\Psi\le M$. For $N=N_0+\Delta$: if $q\le1$, the
slope is at most $4/3\le2-1/k$ and \eqref{eq:Kgrowth1} applies. If $q>1$, then
\eqref{eq:gaphalf} is at least $(kq-1)/3>(k-1)/3>1$, the slope is at most two,
and \eqref{eq:Kgrowth2} applies.
\end{proof}

The identities \eqref{eq:gap0}, \eqref{eq:gap1} and \eqref{eq:gaphalf} are
polynomial identities in $k$, $q$ and $v$ (with $\alpha$ for the last one)
after substituting $N_0=4k^2-3k$, $D=N_0-H$ and the relation between $q$ and
$v$. For example, \eqref{eq:gap0} reads $4k^2-4k+1-kq-(4k^2-3k)v+k^2qv$, and
$k^2qv=4k^2v-(2k-1)^2-2kq$ turns this into $3k(v-q)$.

\section{Four selections}\label{sec:four}

\begin{proposition}\label{prop:four}
Let $k=4$. Then $J=R$ for every $N\ge4$.
\end{proposition}

\begin{proof}
For $N=4$ this is trivial. For $5\le N\le11$ use \cref{prop:tests} and
\cref{lem:easyrange}. For $N\ge64$ or $H\ge32$ use \cref{prop:reduction}. If
$H=0$, then $J\le2N/4\le N-3=M$ by \cref{lem:basic}(3). The remaining cases are
$12\le N\le63$ and $1\le H\le\min(N,31)$, $1{,}422$ pairs $(N,H)$. If $D=0$
there are no hosts, so $z=0$, $Y=0$ and $J\le HU=H/4$, which is at most $R$. Let
$D\ge1$. By \cref{lem:basic}(4), $s=4z/(2m_*)$ satisfies $s\le2D/m_*$, and
$s\le4/m_*$ if $H<3$. For $s\le1$, \cref{lem:compact} applies. The script
\texttt{check\_k4.py} covers $[0,\min(1,2D/m_*)]$, further capped at $4/m_*$
when $H<3$, by intervals on which one rational $\eta\in\{j/256:0\le j\le512\}$
satisfies $F_\eta\le R$ at both endpoints; by convexity this gives $J\le R$ on
the whole interval. For $s\ge1$, which requires $H\ge3$ and $2D\ge m_*$, hence
$D\ge4$ and $m_*\ge8$, the script checks the bound of \cref{lem:halfline} with
$e=1/96$ when $H'<4$. It verifies $\tau\le1$, $q<2$,
$\ell'\le V(q,0)$ and $4q+DV(q,0)\le R$. All $1{,}422$ pairs pass, with
$1{,}402$ compact intervals and no subdivision, and $1{,}232$ half-line
checks.
\end{proof}

\section{Three selections}\label{sec:three}

Let $k=3$. The bound $4/k$ in \cref{lem:low} now exceeds the host maximum
$V(0,0)=1$. We therefore use the low labels in a second way: their spread,
measured by $Y$, also limits how much a selected label can save by padding.
In this section $W=3+Y$ and
\[
 E_b(Y)=\frac{4(1+b)}3-\frac4{3+Y}\qquad(b\ge0).
\]

\begin{lemma}[Padding charge]\label{lem:charge3}
Let $d$ be a diffuse atom with $\mu_d>0$ and $i\in S_d$. Then
$\kappa_d(i)\ge\min\{1/3,x_i/W\}$.
\end{lemma}

\begin{proof}
Let $u=3\kappa_d(i)=(3x_i+x(B))/(3+|B|)$ with $B$ the padding of $d$. If
$u\ge1$ there is nothing to prove. Let $u<1$. Then
$3(x_i-u)=\sum_{j\in B}(u-x_j)$. Each padding label is low, and for
$0\le u\le1$ and $0\le x_j\le2$ we have $u-x_j\le u(1-x_j/2)^2$, because the
difference is $x_j(u-1)-ux_j^2/4\le0$. So $3(x_i-u)\le uY$, that is,
$u\ge3x_i/W$.
\end{proof}

\begin{lemma}\label{lem:bound3}
Let $k=3$. In each of the following three settings,
\begin{equation}\label{eq:bound3}
 J\le 3Q+\eta z+(Q-v)Y+D\max\Bigl\{V(v,\eta),\frac{2+4b}3,E_b(Y)\Bigr\}
\end{equation}
for every $v\ge0$.
\begin{enumerate}
\item Any $s$, $Q=H/9$, $b=0$, any $\eta\ge0$.
\item $0\le s\le1$, $Q=Q(s)=\pp{H-2s(2-s)}/9$, $b=0$, any $\eta\ge0$.
\item $s\ge1$, $\eta=0$, $H'=H-2$, $Q=(H'(1-e)^2+2\tau^2)/9$ and $b=\tau$,
with $e,\tau$ as in \cref{lem:halfline}.
\end{enumerate}
\end{lemma}

\begin{proof}
In all three settings the high labels contribute at most $QW+\lambda
\sum_{\cD}h_j$ with $0\le\lambda\le1/3$: in (1) by \cref{lem:high}, since
the factor $\pp{1-kh_i/(2M_\sigma)}^2$ there is at most one, and
$\lambda=0$; in (2) by \cref{lem:penalty} with
$M_\sigma=m_*$; in (3) by the proof of \cref{lem:halfline}, where there are no
low fillers and the coefficient of a low selected label in a diffuse atom is
$2(1+\tau)/3$. Write $\beta=2(1+b)/3$ for this coefficient in all cases. Let
$j\in\cD$, $t=x_j$ and $y=1-t/2$. By \cref{lem:charge3},
\[
 G_j-\eta a_j+\lambda h_j+vy^2\le a_j(2-t-\eta)
 +r_j\bigl(\beta-\min\{1/3,t/W\}\bigr)+h_j/3+vy^2,
\]
and it suffices to bound the three pure roles. The host role gives at most
$V(v,\eta)$. The filler role gives $t/3+vy^2\le\max\{v,2/3\}$. The diffuse role
gives the larger of $t(\beta-1/3)+vy^2$ and $t(\beta-t/W)+vy^2$. The first is
convex with endpoint values $v$ and $(2+4b)/3$. For the second, replace $W$ by
$W'=\max(W,6)$, which can only increase it. The result is either convex, or
concave with derivative $\beta-4/W'\ge0$ at $t=2$. So its maximum is
$\max\{v,2\beta-4/W'\}$, and $2\beta-4/W'$ equals $E_b(Y)$ if $W\ge6$ and
$(2+4b)/3$ otherwise. Since $\sum_{\cD}a_j=z$,
\[
 J\le QW+\sum_{j\in\cD}(G_j+\lambda h_j)
 =3Q+\eta z+(Q-v)Y+\sum_{j\in\cD}\bigl(G_j-\eta a_j+\lambda h_j+vy_j^2\bigr),
\]
and the bound for each summand gives \eqref{eq:bound3}.
\end{proof}

\begin{lemma}[Analytic ranges]\label{lem:analytic3}
Let $k=3$ and $N\ge6$. Then $J\le R$ in each of the following cases:
\textup{(i)} $H=0$; \textup{(ii)} $H\ge18$; \textup{(iii)} $N\ge37$.
\end{lemma}

\begin{proof}
(i) By \cref{lem:basic}(3), $J\le2N/3\le N-2=M$.

(ii) Use \cref{lem:bound3}(1) with $\eta=0$ and $v=Q=H/9\ge2$. Then
$V(v,0)=v\ge2$ dominates $2/3$ and $E_0(Y)<4/3$, so
$J\le3Q+DQ=H(N+3-H)/9\le K$.

(iii) By (i) and (ii) let $1\le H\le17$. If $H=1$, then $J\le2D/2\le N\le K$,
since $\fl{(N+3)^2/4}\ge9N$ for $N\ge30$. Let $H\ge2$ and use
\cref{lem:bound3}(1) with $\eta=0$ and $v=Q=H/9<2$. As $E_0$ is increasing and
$Y\le D$, we get $J\le\max\{3Q+DV(Q,0),\,3Q+DE_0(D)\}$. The first term is at
most $K$ by the argument of \cref{prop:reduction}: the derivative of
$3q+(N-9q)\cdot4/(4-q)$ is $3+4(N-36)/(4-q)^2\ge0$, and the value at $q=2$ is
$2(N-15)=18(N+3-18)/9\le K$. The second term is
$f(H)=H/3+(N-H)(4/3-4/(N-H+3))$. Its derivative in $H$ is
$-1+12/(N-H+3)^2<0$, so $f(H)\le f(2)=2/3+(N-2)(4/3-4/(N+1))$. At $N=37$ this
is $2488/57<400/9=K(37)$. When $N$ increases by one, $f(2)$ increases by at
most $4/3$ and $K$ by at least $(N+3)/18>2$.
\end{proof}

\subsection{The certificate test}
For $6\le N\le36$ and $1\le H\le\min(N,17)$ we verify \eqref{eq:bound3} by
computer. The following lemma states exactly what the routine
\texttt{certify} in \texttt{check\_k3.py} proves.

\begin{lemma}\label{lem:certify}
Let $D\ge1$, $Q\in[0,2)$, $\eta\ge0$, $b\ge0$ and $\phi\ge0$ be rational. Put
$\bar r=(R-3Q-\phi)/D$ and $\omega=4(1+b)/3$. Suppose that
$\bar r\ge(2+4b)/3$. Let $v=\bar r$ if $\bar r\ge2-\eta$ and
$v=(4\bar r-(2-\eta)^2)/(\bar r+2\eta)$ otherwise, and suppose that $v\ge Q$.
Suppose finally that one of the following holds:
\begin{enumerate}
\item[(A)] the quadratic $((v-Q)y+D(\bar r-\omega))(3+y)+4D$ is nonnegative
for $0\le y\le D$;
\item[(B)] $\bar r<\omega\le2-\eta$, $Y_0=4/(\omega-\bar r)-3\ge0$, and the
quadratic $(4-Q)y(3+y)-D\bigl((\omega+2\eta)(3+y)-4\bigr)$ is nonnegative for
$Y_0\le y\le D$.
\end{enumerate}
Then for every $Y\in[0,D]$ there is $v_Y\ge0$ such that
\[
 3Q+\phi+(Q-v_Y)Y+D\max\{V(v_Y,\eta),(2+4b)/3,E_b(Y)\}\le R .
\]
\end{lemma}

\begin{proof}
By \cref{lem:V}(3), $V(v,\eta)=\bar r$. Fix $Y$. If $E_b(Y)\le\bar r$, take
$v_Y=v$: the maximum is $\bar r$ and $(Q-v)Y\le0$. Let $E=E_b(Y)>\bar r$. In
case (A) take $v_Y=v$. We need $(v-Q)Y+D(\bar r-E)\ge0$, which is (A) at
$y=Y$ divided by $3+Y$. In case (B), $Y>Y_0$ because $E_b(Y_0)=\bar r$ and
$E_b$ is increasing. Since $E\le\omega\le2-\eta$, the number
$v_Y=(4E-(2-\eta)^2)/(E+2\eta)$ satisfies $V(v_Y,\eta)=E$ by \cref{lem:V}(3)
(if $E=2-\eta$, then $v_Y=E$ and $V(E,\eta)=E$). Here $\bar r<2-\eta$, so
$v(\bar r+2\eta)=4\bar r-(2-\eta)^2$ by definition. Subtracting this from
$v_Y(E+2\eta)=4E-(2-\eta)^2$ gives
\[
 (v_Y-Q)(E+2\eta)=(v-Q)(\bar r+2\eta)+(4-Q)(E-\bar r)\ge(4-Q)(E-\bar r).
\]
So $v_Y\ge Q\ge0$, and $(v_Y-Q)Y\ge D(E-\bar r)$ follows from
$(4-Q)Y\ge D(E+2\eta)$, which is (B) at $y=Y$ divided by $3+Y$. This is the
required inequality.
\end{proof}

\begin{lemma}[Interpolation]\label{lem:interp3}
Let $0\le s_0<s_1\le1$ and $\eta\ge0$. Suppose the hypotheses of
\cref{lem:certify} hold for $D$, $Q=Q(s_\iota)$, $\eta$, $b=0$ and
$\phi=\eta z(s_\iota)$, for $\iota=0,1$, where $z(s)=2m_*s/3$. Then $J\le R$
whenever $s\in[s_0,s_1]$.
\end{lemma}

\begin{proof}
For fixed $Y$ let $\Gamma(s)$ be the infimum over $v\ge0$ of the right side of
\eqref{eq:bound3} with $Q=Q(s)$ and $b=0$. It equals
$Q(s)(3+Y)+\eta z(s)$ plus a quantity that does not depend on $s$, so it is
convex in $s$. \Cref{lem:certify} gives $\Gamma(s_0)\le R$ and
$\Gamma(s_1)\le R$ for every $Y\in[0,D]$. Hence $\Gamma(s)\le R$ on
$[s_0,s_1]$, and $J\le\Gamma(s)$ by \cref{lem:bound3}(2).
\end{proof}

\begin{lemma}[Two special cases]\label{lem:special3}
Let $k=3$.
\begin{enumerate}
\item If $H=2$, $6\le N\le8$ and $z\ge3N/4-1$, then $J\le M$.
\item If $(N,H)=(6,1)$, then $J\le4=R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Here $z>2$, so $F=\cH$ and there are no low fillers. Let $\delta=2/N-1/6>0$.
A diffuse atom has at most $N$ labels, so $\kappa_d(i)\ge x_i/N\ge z/N$ for
$i\in F$, and the gains of the two high labels total at most
$(2/3-z/N)_+(r_{i_1}+r_{i_2})$. Each diffuse atom selects at least one low
label, so $r_{i_1}+r_{i_2}\le2\sum_{\cD}r_j$. Since
$2(2/3-z/N)\le2/N-1/6=\delta$, the high gains are at most
$\delta\sum_{\cD}r_j$. Add this amount to the low labels. A low label with
$x_j=t$ then has host role $t(2-t)\le1$ and diffuse role at most
$t(2/3+\delta-t/N)$. The latter is nondecreasing on $[0,2]$, since
$2/3+\delta-4/N=1/2-2/N\ge0$, and equals $2(1/2)=1$ at $t=2$. So $J\le D=N-2=M$.

(2) Here $R=4$, $J\ge4$, $D=5$, $m_*=8$, and $z\le2$, so $s\le3/8$. The high
label has $x\le J$, so the low labels have total mass at least $3J-J\ge8$.
Hence $Y\le\sum_{\cD}y_j\le5-4=1$, and any $l$ low labels have total mass at
least $2l-2$. For a low selected label with $x_j=t$ and padding of size $l\ge1$,
$\kappa_d(j)\ge(t+(2l-2)/3)/(3+l)\ge t/4$, because $4(2l-2)/3\ge t(l-1)$; for
$l=0$, $\kappa_d(j)=t/3$. By \cref{lem:penalty}, $\lambda\le3U/8\le1/6\le
2/3-t/4$. With $\eta=1/2$ and $q=Q(s)\le1/9$, the diffuse and filler roles give
at most $t(2/3-t/4)+Q(1-t/2)^2\le4/9+Q\le9/16\le V(Q,1/2)$. So
$J\le3Q+5V(Q,1/2)+z/2$ with $z=16s/3$. This is convex in $s$. It equals
$283/84$ at $s=0$ and $61/16$ at $s=3/8$, and both are less than $4$.
\end{proof}

\begin{proposition}\label{prop:three}
Let $k=3$. Then $J=R$ for every $N\ge3$.
\end{proposition}

\begin{proof}
For $N=3$ this is trivial. For $N\in\{4,5\}$ use \cref{prop:tests} and
\cref{lem:easyrange}. For $N\ge6$, \cref{lem:analytic3} leaves
$6\le N\le36$ and $1\le H\le\min(N,17)$, $461$ pairs. The script
\texttt{check\_k3.py} treats each pair as follows. If $D=0$, then
$J\le HU=H/3\le R$. The pair $(6,1)$ is \cref{lem:special3}(2). If $H\ge2$
and $D\ge6$, the half-line $s\ge1$ is possible; then the script finds
$e\in\{j/512:0\le j\le40\}$ (or $e=0$ when $H'\ge3$) such that the hypotheses
of \cref{lem:certify} hold for $Q=(H'(1-e)^2+2\tau^2)/9$, $\eta=0$, $b=\tau$,
$\phi=0$; then $J\le R$ by \cref{lem:bound3}(3). If $H<2$ or $D<6$, then
$s<1$ by \cref{lem:basic}(4). The compact range is $0\le s\le s_{\max}$ with
$s_{\max}=\min(1,3D/(2m_*))$, capped at $3/m_*$ if $H<2$. It is covered by
intervals on which either \cref{lem:interp3} applies with one $\eta$ from a
fixed rational list, or \cref{lem:special3}(1) applies because $H=2$, $N\le8$
and $z\ge3N/4-1$ at the left endpoint. Intervals are halved when neither
applies. The script stops with an error if an interval narrower than $1/64$
would have to be halved. This does not happen, and all pairs pass.
\end{proof}

\section{Two selections}\label{sec:two}

Let $k=2$. A vertex atom has a host and one filler, which we call its
companion; $F=\{f\}$ consists of a single label. In this section $\rho=R$ and
\[
 \Phi:=\Phi(R\nu_*)=2R-R^2c_* .
\]
By \eqref{eq:phi}, $\Phi\ge R$, and it suffices to show $\Phi\le R$. Now
$|\mu|=R$, $\sum_ix_i=2R$, $\sum_ia_i=\sum_ih_i=z$, $W=2+Y$ and $U=W/4$. For
$N<10$, $R=N-1$; for $N\ge10$, $R=K=\fl{(N+2)^2/4}/4$.

\subsection{Preliminaries}

\begin{lemma}\label{lem:radius2}
Let $k=2$ and $N\ge6$.
\begin{enumerate}
\item $z\le D$ and $Y\le D-3z/4$.
\item If $H\ge2$, then $z\le R-2$.
\item If $H=0$, then $\sum_jy_j=N-R\le1$, $Y\le1$ and $z\le2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $z\le D$ is \cref{lem:basic}(4). Since $x_j\ge a_j$ and $a_j\le1$,
$y_j^2\le(1-a_j/2)^2\le1-3a_j/4$, and summing over $\cD$ gives the second
claim.
(2) If $z\le2$, then $z\le N-3\le R-2$. If $z>2$, the companion of every
vertex atom is $f$ and $f$ is high (\cref{lem:basic}(5)). Another high label
$i\ne f$ is neither a host nor a companion, so $2<x_i=r_i\le R-z$.
(3) All labels are low, so $\sum_jy_j=N-\sum_jx_j/2=N-R\le1$. Then $Y\le
\sum_jy_j\le1$, and $z\le x_f\le2$.
\end{proof}

For a label $i$ with $t=x_i$ put
\[
 u(t)=\min_{B\subseteq\cD}\frac{2t+x(B)}{2+|B|},\qquad w(t)=1-u(t)/2 .
\]
Then $2/k-\kappa_i=w(t)$, so by \cref{lem:gain}
\begin{equation}\label{eq:gain2}
 G_i\le a_i(2-t)+r_iw(t).
\end{equation}

\begin{lemma}\label{lem:pad2}
Let $k=2$ and $t=x_i\ge0$.
\begin{enumerate}
\item The set $B^*=\{j\in\cD:x_j<u(t)\}$ attains $u(t)$, and
$2\bigl(w(t)-1+t/2\bigr)=\sum_{j\in\cD}\pp{y_j-w(t)}$.
\item $tw(t)\le(m-x(B^*)/2)^2/(4m)\le W/4$, where $m=2+|B^*|$.
\item If $i\in\cD$, then $0\le w(t)\le1$ and
$w(t)\le\max\{1/2,1-t/W\}$.
\item If $i\in\cH$ and $M_1\ge2+\min\{D,\sqrt{DY}\}$, then
$G_i\le(W/4)(1-h_i/M_1)_+^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $B$ attain $u=u(t)$. Adding a label with $x_j<u$ or removing one with
$x_j>u$ would lower the ratio, so $\{x_j<u\}\subseteq B\subseteq\{x_j\le u\}$.
Removing labels with $x_j=u$ keeps the ratio equal to $u$. So $B^*$ attains
$u$, and $2(t-u)=\sum_{j\in B^*}(u-x_j)=\sum_{\cD}\pp{u-x_j}$. Substitute
$u=2-2w$ and $x_j=2-2y_j$.

(2) With $s=x(B^*)$ we have $tw=t(1-(t+s/2)/m)\le(m-s/2)^2/(4m)$, and
$m-s/2=2+\sum_{B^*}y_j$ satisfies $(m-s/2)^2\le m(2+Y)$ by Cauchy--Schwarz.

(3) Taking $B=\emptyset$ gives $u\le t\le2$, and $u\ge0$. If $w\ge1/2$, then
$\pp{y-w}\le(1-w)y^2$ for $0\le y\le1$: the difference is convex in $y$,
vanishes at $y=1$ and has derivative $1-2w\le0$ there. By (1),
$2(w-1+t/2)\le(1-w)Y$, that is, $t\le(1-w)W$.

(4) This is \cref{lem:high} with $M_\sigma=M_1$. Indeed, for every
$B\subseteq\cD$, Cauchy--Schwarz gives
$2+\sum_{j\in B}y_j\le2+\min\{|B|,\sqrt{|B|Y}\}$.
\end{proof}

\subsection{Large layers}

\begin{lemma}\label{lem:large2}
Let $k=2$ and $N\ge6$. If $H\ge8$ or $N\ge16$, then $\Phi\le K\le R$.
\end{lemma}

\begin{proof}
\emph{Case $H\ge8$.} Put $q=H/4\ge2$. The high labels give at most
$HW/4=H/2+qY$. For a low label with $x_j=t$, the host role gives
$t(2-t)+qy_j^2\le V(q,0)=q$, the diffuse role gives at most
$t+q(1-t/2)^2\le\max\{q,2\}=q$ (as $w\le1$), and the companion role gives
$qy_j^2\le q$. So $\Phi\le H/2+Dq=H(N+2-H)/4\le K$.

\emph{Case $H<8$ and $N\ge16$.} Call a low label $i$ \emph{middle} if
$tw(t)>1$, where $t=x_i$. Then $t>1$ and $u(t)<2-2/t\le1$, so the set $B^*$
of \cref{lem:pad2}(1) contains only labels with $x_j<1$, none of them middle.
Let $Y_0$ be the sum of $y_j^2$ over the low labels that are not middle, and
$U_0=(2+Y_0)/4$. With $m=2+|B^*|$ and $\sigma=m-x(B^*)/2$, Cauchy--Schwarz
gives $\sigma^2\le m(2+Y_0)$, so
\[
 U_0-tw(t)\ge\frac{\sigma^2-4t(\sigma-t)}{4m}=\frac{(\sigma-2t)^2}{4m}.
\]
Since $u(t)\ge2t/m$ we have $m>t^2/(t-1)\ge4$, so $m\ge5$. Also
$\sigma-2t=mw(t)-t>m/t-t>0$. As $(m-t^2)^2/m$ increases for $m\ge t^2$,
\[
 U_0-tw(t)\ge\frac{(m-t^2)^2}{4mt^2}\ge\frac{(5-t^2)^2}{20t^2}\ge2y_i^2 .
\]
The last inequality is $(5-t^2)^2\ge10t^2(2-t)^2$. It holds for $1\le t\le2$,
since $(5-t^2)^2-10t^2(2-t)^2$ factors as
$\bigl((\sqrt{10}-1)t^2-2\sqrt{10}t+5\bigr)\bigl(5-t^2+\sqrt{10}t(2-t)\bigr)$,
the first factor has discriminant $60-20\sqrt{10}<0$, and the second is positive
for $1\le t\le2$. The host role of a middle label gives $t(2-t)\le1<tw(t)$, so
its gain is at most $U_0-2y_i^2$ in every mixture of roles.

The $H$ high labels give at most $HW/4=H(2+Y_0)/4+(H/4)\sum_{\mathrm{mid}}y_i^2$,
and $(H/4)y_i^2<2y_i^2$. Let $H_1$ be $H$ plus the number of middle labels and
$q=H_1/4$. The high and middle labels together give at most
$H_1(2+Y_0)/4=H_1/2+qY_0$. A remaining low label with $t\le1$ has gain at most
$t(2-t)$, and one with $1<t\le2$ has gain at most one; adding $qy^2$ gives at
most $V(q,0)$ in both cases, since $V(q,0)\ge1+q/4$ (take $t=1$ in
\eqref{eq:V}). So $\Phi\le H_1/2+(N-H_1)V(q,0)$. If $H_1\ge8$, this is at most
$H_1(N+2-H_1)/4\le K$. Otherwise the derivative of $2q+4(N-4q)/(4-q)$ is
$2+4(N-16)/(4-q)^2\ge0$, and the value at $q=2$ is $2(N-6)\le K$.
\end{proof}

\begin{lemma}\label{lem:nohigh2}
Let $k=2$, $6\le N\le15$ and $H=0$. Then $\Phi\le R$.
\end{lemma}

\begin{proof}
By \cref{lem:radius2}(3), $Y\le1$ and $z\le2$, so $tw(t)\le3/4$ for every
label. Let $\epsilon=7/25$ and subtract $\epsilon a_j$ from each gain,
adding $\epsilon z$ back. The host role then gives
$t(2-t-\epsilon)\le(2-\epsilon)^2/4=1849/2500\le3/4$. So
$\Phi\le3N/4+\epsilon z\le3N/4+2\epsilon\le N-1\le R$ for $7\le N\le15$. Let
$N=6$, so $R=5$. If $z\le7/4$, then $\Phi\le9/2+49/100<5$. If $z>7/4$, then
$x_f\ge z>7/4$, so the host coefficient $2-x_f-\epsilon$ of $f$ is negative.
Also $r_f=x_f-(a_f+h_f)\le2-z<1/4$, because every vertex atom selects $f$. So
the gain of $f$ is at most $1/4$, and $\Phi\le5\cdot3/4+1/4+2\epsilon<5$.
\end{proof}

\subsection{Bounds for the finite check}

Let $6\le N\le15$, $1\le H\le7$ and $D\ge1$. Fix an interval
$Y_{\mathrm{lo}}\le Y\le Y_{\mathrm{hi}}$ with $Y_{\mathrm{hi}}\le D$. Let
$M_1$ be a rational number with $M_1\ge\max\{4,2+\sqrt{DY_{\mathrm{hi}}}\}$,
or $M_1=D+2$ with $D\ge2$. Put
\[
 c=1-\pp{1-z/M_1}^2,\qquad Q=\frac{H-c}4,
\]
and, for $Y\le2$,
\[
 \Theta(v,Y)=v+\frac{(1-v)^2}{4/W-v}\quad(0\le v<1),\qquad\Theta(1,Y)=1 .
\]

\begin{lemma}\label{lem:rect2}
In this setting the following bounds hold.
\begin{enumerate}
\item $\Phi\le QW+\sum_{j\in\cD}\{a_j(2-t_j)+r_jw(t_j)+\lambda h_j\}$ with
$t_j=x_j$ and $0\le\lambda\le\min\{1/2,W/8\}$.
\item \textup{(small $Y$)} If $Y\le2$, $0\le v\le1$ and $\epsilon\ge0$, then
\[
 \Phi\le QW+D\max\{V(v,\epsilon),\Theta(v,Y)\}+\epsilon z-vY .
\]
\item \textup{(large $Y$)} If $Y\ge2$, $\theta=2-4/W$, $0\le\epsilon\le4/W$
and $v=(4\theta-(2-\epsilon)^2)/(\theta+2\epsilon)$, then
$\Phi\le QW+D\theta+\epsilon z-vY$.
\item \textup{(direct)} $\Phi\le QW+2(D-Y)$.
\item \textup{(contact)} If $H\ge6$, $D\ge2$, $M_1=D+2$ and $Q\ge2-4/M_1$, then
\[
 \Phi\le\frac{HM_1}4+\Bigl(\frac32-\frac H4\Bigr)z
 +\Bigl(\frac3{4M_1}-\frac{1-H/16}{D}\Bigr)z^2 .
\]
\end{enumerate}
For fixed $v,\epsilon$ the right sides of \textup{(2)} and \textup{(4)} are
convex in $Y$ and in $z$ separately, and the right side of \textup{(3)} is
convex in $z$.
\end{lemma}

\begin{proof}
(1) \Cref{lem:penalty} with $k=2$, $M_\sigma=M_1$ (valid by
\cref{lem:pad2}(4)) gives $\sum_{\cH}G_i\le WQ+\lambda\sum_{\cD}h_j$ with
$\lambda\le W/(2M_1)$; here $H-c\ge0$. Also $W\le M_1$, because
$Y\le Y_{\mathrm{hi}}\le\sqrt{DY_{\mathrm{hi}}}$, or $Y\le D$ when $M_1=D+2$.
So $\lambda\le1/2$, and $\lambda\le W/8$ since $M_1\ge4$. Add
\eqref{eq:gain2} for the low labels.

(2)--(4) Add $vy_j^2-\epsilon a_j$ to each low term in (1) and pay back
$\epsilon z-vY$. The host role gives at most $V(v,\epsilon)$. By
\cref{lem:pad2}(3), $w\le\max\{1/2,1-t/W\}$, and $\lambda\le1/2$.

For (2), let $Y\le2$, so $W\le4$. If $t\le W/2$, then $1-t/W\ge1/2$, and both
the diffuse and the companion role give at most
$g(t)=t(1-t/W)+v(1-t/2)^2$. As $1/W\ge v/4$, $g$ is concave and its maximum
over $\mathbb R$ is $\Theta(v,Y)$. If $t\ge W/2$, then $tw(t)\le W/4$ by
\cref{lem:pad2}(2), $t\lambda\le2W/8$, and $y^2\le(1-W/4)^2$, so both roles
give at most $W/4+v(1-W/4)^2=g(W/2)$.

For (3), let $Y\ge2$, so $W\ge4$ and $1-t/W\ge1/2\ge\lambda$ for $t\le2$. Both
roles give at most $t(1-t/W)+vy^2$, whose maximum on $[0,2]$ is
$\max\{v,\theta\}$: it is convex, or concave with derivative $1-4/W\ge0$ at
$t=2$. Also $\theta-v=(\theta-2+\epsilon)^2/(\theta+2\epsilon)\ge0$, $v\ge0$
because $\theta\ge1$, and $V(v,\epsilon)=\theta$ by \cref{lem:V}(3) since
$v\le2-\epsilon$. So the maximum of the three roles is $\theta$.

For (4) take $v=2$ and $\epsilon=0$. The host role gives
$t(2-t)+2y^2=2-t^2/2\le2$, and the other roles give at most
$t+2y^2\le2$, because $w\le1$ and $\lambda\le1$.

(5) Since $m\le2+D=M_1$ for every padding set, $u(t)\ge2t/M_1$ and
$w\le1-t/M_1$. As $Q\ge2-4/M_1\ge1$, the linear function $1-t/M_1$ is at most
$Q(1-t/4)$ at $t=0$ and $t=2$, hence on $[0,2]$; also $\lambda\le1/2\le Q/2$.
So a low label with $x_j=t$ contributes, after adding $Qy_j^2$, at most
\[
 a_j(2-t)+(t-a_j)Q(1-t/4)+Q(1-t/2)^2=Q+a_j\bigl(2-Q-t(1-Q/4)\bigr),
\]
and $t\ge a_j$, $Q\le7/4$, give at most $Q+(2-Q)a_j-(1-Q/4)a_j^2$. Summing and
using $\sum_{\cD}a_j^2\ge z^2/D$, we get
$\Phi\le M_1Q+(2-Q)z-(1-Q/4)z^2/D$. Substituting
$Q=(H-2z/M_1+z^2/M_1^2)/4$ (valid as $z\le D<M_1$) gives the displayed
quadratic plus
\[
 -z^3\Bigl(\frac1{4M_1^2}+\frac1{8DM_1}\Bigr)+\frac{z^4}{16DM_1^2},
\]
which is nonpositive because $z\le D\le4D$.

Convexity: $Q$ is convex in $z$; $\Theta$ is convex in $Y$, because
$\Theta-v=(1-v)^2(2+Y)/(4-2v-vY)$ and $(2+Y)/(4-2v-vY)$ is either affine or
$-1/v+(4/v)/(4-2v-vY)$; the other terms are affine.
\end{proof}

\subsection{The crossover layer}

\begin{lemma}\label{lem:ten}
Let $k=2$, $N=10$, $1\le H\le3$ and $z\ge23/4$. Then $\Phi\le9=R$.
\end{lemma}

\begin{proof}
Since $z>2$, $f$ is high, $h_f=z$, and $f$ is the only companion. Put
$Z=\sum_{\cD}\pp{1-x_j}$, $\zeta=2+Z$ and $m_*=2+D\ge9$. As
$1-x_j\le1-a_j$ and $a_j\le1$, $Z\le D-z$. For any $B\subseteq\cD$ with
$m=2+|B|$ we have $x(B)\ge|B|-Z=m-\zeta$. Hence, for every label,
\begin{equation}\label{eq:wten}
 w(t)\le\max\Bigl\{1-\frac t\zeta,\ \frac12+\frac{\zeta-2t}{2m_*}\Bigr\}.
\end{equation}
Indeed, for the minimizing $B$, if $m\le\zeta$ then $w\le1-t/m\le1-t/\zeta$,
and if $m>\zeta$ then $w\le1/2+(\zeta-2t)/(2m)$, which is monotone in $m$ on
$[\zeta,m_*]$ and equals $1-t/\zeta$ at $m=\zeta$.

Let $\delta=(2-Z)_+/(2m_*)$ if $H=1$ and $\delta=0$ otherwise. If $H=1$ every
diffuse atom selects at least one low label, so we may lower the coefficient
of $f$ in each diffuse atom from $1$ to $1-\delta$ and raise that of the low
labels to $1+\delta$. A high label $i\ne f$ has $a_i=h_i=0$, and as in
\cref{lem:high} its gain is at most $(m-x(B)/2)^2/(4m)$, which is at most
$m/4\le\zeta/4$ if $m\le\zeta$ and at most $(m+\zeta)^2/(16m)$ if $m>\zeta$.
The latter increases in $m$, and $\zeta/4\le(m_*+\zeta)^2/(16m_*)$, so
$G_i\le(m_*+\zeta)^2/(16m_*)$. For $f$, the same computation gives
$G_f\le((1-\delta)m-z-x(B)/2)_+^2/(4m)$, and
$(1-\delta)m-x(B)/2\le(1/2-\delta)m+\zeta/2$ for every $m$. Since
$\zeta/2\le(2+D)/2\le11/2<z$ and $\delta\le1/m_*<1/2$, the function $((1/2-\delta)m+\zeta/2-z)_+/\sqrt m$ is
nondecreasing in $m$, and
\[
 G_f\le\frac{\bigl((m_*+\zeta)/2-z-\delta m_*\bigr)_+^2}{4m_*}.
\]

Low labels have no companion weight. Let $t=x_j$. If $t\le1$, then
$w+\delta\le1+(1-t)/m_*\le2-t$. For the first inequality we show that each
term in \eqref{eq:wten} plus $\delta$ is at most $1+(1-t)/m_*$. Note that
$2\le\zeta<m_*$, since $Z\le D-z<D$, and that $\delta>0$ only if $\zeta<4$, in
which case $\delta=(4-\zeta)/(2m_*)$. For the second term, if $\delta=0$ the
claim is $\zeta\le m_*+2$, and if $\delta>0$ the sum equals $1/2+(2-t)/m_*$,
which is at most $1+(1-t)/m_*$ because $m_*\ge2$. For the first term, if
$\delta=0$ the claim holds because $t\le1$, and if $\delta>0$ it reads
$(4-\zeta)/2\le1-t+tm_*/\zeta$, which holds because the left side is at most
$1$ and $tm_*/\zeta\ge t$. So the gain is at most $t(2-t)=1-(1-t)^2$. Let
$1<t\le2$; the host role gives $t(2-t)\le1$. Suppose $Z\le2$ and put
$\delta'=(4-\zeta)/(2m_*)\ge\delta$. The two terms in \eqref{eq:wten} differ by
$(2t-\zeta)(1/(2\zeta)-1/(2m_*))$, so the second is the larger one exactly
when $t\ge\zeta/2$. For $t\ge\zeta/2$ we get
$t(w+\delta')\le t/2+t(2-t)/m_*\le1$, because $t\le m_*/2$. For $t\le\zeta/2$,
the function $t(1-t/\zeta+\delta')$ increases up to $t=\zeta/2$, where it
equals $\zeta/4+\zeta(4-\zeta)/(4m_*)$. This is increasing in
$\zeta\in[2,4]$ because $m_*\ge9$, and equals $1$ at $\zeta=4$. So
$t(w+\delta)\le1$. If $Z>2$, then $\delta=0$ and $\zeta>4\ge2t$, so the first term in
\eqref{eq:wten} is the larger one and
$tw\le t(1-t/\zeta)\le2-4/\zeta=1+\epsilon_Z$ with
$\epsilon_Z=(Z-2)/(Z+2)$. Let $\ell$ be the number of low labels with $x_j\le1$, so that
$Z=\sum_{x_j\le1}(1-x_j)$. By Cauchy--Schwarz (and with $Z^2/\ell=0$ if
$\ell=0$),
\[
 \sum_{\cD}G_j\le D-\frac{Z^2}{\ell}+(D-\ell)\epsilon_Z^+,\qquad
 \epsilon_Z^+=\frac{(Z-2)_+}{Z+2}.
\]

\emph{$H=2,3$.} Here $\delta=0$, $Z\le D-23/4$, so $Z\le5/4$ if $H=3$ and
$Z\le9/4$ if $H=2$. If $2<Z\le9/4$, then $\epsilon_Z\le1/17\le Z^2/D^2$. In
both cases the low sum is at most $D-Z^2/D$, because
$Z^2/\ell-(D-\ell)Z^2/D^2-Z^2/D=Z^2(D-\ell)^2/(\ell D^2)\ge0$. Using $z\ge23/4$
in $G_f$, we get $\Phi\le\varphi_H(Z)$ with
\[
 \varphi_H(Z)=D-\frac{Z^2}D+\frac{(H-1)(m_*+2+Z)^2}{16m_*}
 +\frac{(m_*+2+Z-23/2)^2}{16m_*},
\]
and the script checks the quadratic inequality $\varphi_H(Z)\le9$ for
$0\le Z\le D-23/4$.

\emph{$H=1$.} Here $D=9$, $m_*=11$ and $Z\le13/4$. If $Z\le2$, the numerator in
$G_f$ is at most $11/2+Z-z\le Z-1/4$, so $G_f\le Z^2/44\le Z^2/9$, and
$\Phi\le9$. If $2<Z\le13/4$, then $\delta=0$, $\epsilon_Z\le Z^2/36$ (checked
as a cubic inequality), and with $\ell(D-\ell)\le D^2/4$ the low sum is at most
$9-7Z^2/144\le9-28/144$. The numerator in $G_f$ is at most $(2Z+3)/4$, so
$G_f\le(2Z+3)^2/704\le(19/2)^2/704<28/144$.
\end{proof}

\subsection{The finite check and small layers}

\begin{proposition}\label{prop:two-mid}
Let $k=2$ and $6\le N\le15$. Then $\Phi\le R$.
\end{proposition}

\begin{proof}
If $H=0$ use \cref{lem:nohigh2}; if $H\ge8$ use \cref{lem:large2}; if $D=0$
then $\Phi\le H/2\le R$. Let $1\le H\le7$ and $D\ge1$ ($67$ pairs). By
\cref{lem:radius2}, $(z,Y)$ lies in the region $0\le Y\le D$,
$0\le z\le z_{\mathrm{top}}$, $Y+3z/4\le D$, where $z_{\mathrm{top}}=D$, or
$\min\{D,R-2\}$ if $H\ge2$. For $N=10$ and $H\le3$ the part $z\ge23/4$ is
\cref{lem:ten}. The script \texttt{check\_k2.py} covers the rest of the region
by rectangles $[Y_{\mathrm{lo}},Y_{\mathrm{hi}}]\times
[z_{\mathrm{lo}},z_{\mathrm{hi}}]$, starting from a split of each coordinate at
$2$. A rectangle is accepted if one of the following holds:
(a) the contact bound of \cref{lem:rect2}(5) applies, with
$Q\ge2-4/M_1$ checked at $z_{\mathrm{hi}}$ (as $Q$ decreases in $z$) and a
nonpositive coefficient of $z^2$, so that $\Phi\le HM_1/4=H(N+2-H)/4\le R$;
(b) $Y_{\mathrm{lo}}+3z_{\mathrm{lo}}/4>D$, so the rectangle misses the region;
(c) the direct bound (4) is at most $R$ at the four corners;
(d) $Y_{\mathrm{hi}}\le2$ and for some $v,\epsilon$ from a rational list the
bound (2) is at most $R$ at the four corners;
(e) $Y_{\mathrm{lo}}\ge2$ and for some $\epsilon\le4/(2+Y_{\mathrm{hi}})$ from a
rational list, for $z\in\{z_{\mathrm{lo}},z_{\mathrm{hi}}\}$, the function
$(R-\text{bound (3)})(2+Y)^2(\theta+2\epsilon)$, a cubic polynomial in $Y$, has
nonnegative Bernstein coefficients on $[Y_{\mathrm{lo}},Y_{\mathrm{hi}}]$.
In (c)--(e), $M_1$ is $\max\{4,2+\bar s\}$ with $\bar s$ a dyadic rational at
least $\sqrt{DY_{\mathrm{hi}}}$. By the convexity statements of
\cref{lem:rect2}, acceptance proves $\Phi\le R$ on the rectangle. Rejected
rectangles are halved, alternately in $Y$ and in $z$. All rectangles are
accepted.
\end{proof}

\begin{lemma}\label{lem:enum2}
Let $k=2$ and $N\in\{3,4,5\}$. Then $c_*=1/(N-1)=1/R$.
\end{lemma}

\begin{proof}
Let $\nu$ be a minimizer and relabel so that $x(\nu)$ is nondecreasing in the
label. For fixed selected sets, $C=x(\nu)^\top P$ is linear in the probability
vectors. Replacing each atom by an atom with the same selected set and the
least value of $x(\nu)^\top p$ keeps $x$ and does not increase $C$. So there is
a minimizer supported on the set $\mathcal T$ of atoms consisting, for each pair
$S=\{i<j\}$, of the vertex atom with host $i$ and the diffuse atoms whose
padding is a nonempty initial segment of $[N]\setminus S$. Let $\nu$ now be a
minimizer on $\Delta(\mathcal T)$ with the fewest atoms in its support $I$.
All weights of $\nu$ on $I$ are positive, and $(\bC\nu)_a$ is the same for
all $a\in I$ by \cref{lem:kkt}. So for $d$ in
$T_I=\{d\in\mathbb R^I:\sum_ad_a=0\}$ we have
$C(\nu+\epsilon d)=C(\nu)+\epsilon^2d^\top\bC d$, and $d^\top\bC d\ge0$. If
$d^\top\bC d=0$ for some $d\ne0$, then $C$ is constant along $\nu+\epsilon d$,
and moving until a weight vanishes gives a minimizer with a smaller support.
So the form is positive definite on $T_I$. If $\sum_{a\in I}d_a\one_{S_a}=0$ for some $d\ne0$, then
$\sum_ad_a=0$, $x(d)=0$ and $d^\top\bC d=x(d)^\top P(d)=0$, a contradiction.
So the selected sets in $I$ are distinct and linearly independent, $|I|\le N$,
and $\bC_{aa}+\bC_{bb}-2\bC_{ab}>0$ for $a\ne b$ in $I$. The point $\nu$ is the
unique stationary point of $C$ on the affine hull of $I$. The script
\texttt{enumerate\_k2.py} lists all subsets of $\mathcal T$ with distinct
selected sets, at most $N$ atoms and $\bC_{aa}+\bC_{bb}-2\bC_{ab}>0$ for all
pairs, solves for the stationary point exactly, keeps those with positive
weights and positive definite tangent form, and records the values. Every
recorded value is the value of a point of $\Delta(\cA)$, so the least recorded
value is $c_*$. It equals $1/(N-1)$ for $N=3,4,5$.
\end{proof}

\begin{theorem}\label{thm:two}
Let $k=2$. Then $c_*=1/R$ for every $N\ge2$.
\end{theorem}

\begin{proof}
For $N=2$ this is trivial, for $3\le N\le5$ it is \cref{lem:enum2}, for
$6\le N\le15$ it is \cref{prop:two-mid}, and for $N\ge16$ it is
\cref{lem:large2}. In the last two cases $\Phi\le R$ gives $c_*\ge1/R$, and
\cref{prop:upper} gives the reverse inequality.
\end{proof}

\section{Proof of the main theorem}\label{sec:proof}

\begin{proof}[Proof of \cref{thm:main}]
By \cref{prop:stqp}, $\inf L=(N/k)c_*$, and by \cref{prop:upper},
$c_*\le1/R$. For $k=N$ both sides of \eqref{eq:main} equal one. For $k\ge5$:
if $N\le(k-1)^2$ use \cref{prop:tests} and \cref{lem:easyrange}; otherwise
use \cref{thm:many}. For $k=4$, $k=3$ and $k=2$ use \cref{prop:four},
\cref{prop:three} and \cref{thm:two}. The statement about which term is the
minimum is \cref{lem:crossover}.
\end{proof}

\Cref{tab:cert} lists exactly the pairs whose lower bound uses a computer check.
Every pair with $N\ge64$ is analytic, and so is every pair with $k\ge5$ and
$N\ge25$.

\begin{table}[t]
\caption{Pairs $(N,k)$ whose lower bound uses a computer check. All other
pairs with $2\le k\le N$ have analytic proofs.}
\label{tab:cert}
\begin{tabular}{@{}lll@{}}
\toprule
$k$ & $N$ & check\\
\midrule
$2$ & $3\le N\le5$ & support enumeration (\cref{lem:enum2})\\
$2$ & $6\le N\le15$ & rectangle certificates (\cref{prop:two-mid})\\
$3$ & $N\in\{4,5\}$ & one integer comparison each (\cref{lem:easyrange})\\
$3$ & $6\le N\le36$ & interval certificates (\cref{prop:three})\\
$4$ & $5\le N\le11$ & one integer comparison each (\cref{lem:easyrange})\\
$4$ & $12\le N\le63$ & interval certificates (\cref{prop:four})\\
$k\ge5$ & $k<N\le\min\{24,(k-1)^2\}$ & one integer comparison each
(\cref{lem:easyrange})\\
\bottomrule
\end{tabular}
\end{table}

In particular, the value $4/7$ for $(N,k)=(8,2)$ rests on the rectangle
certificates, and the value $4/15$ for $(48,4)$ rests on the interval
certificates for $k=4$. The value $8/57$ for $(64,8)$ is analytic
(\cref{thm:many}).

\section{The computer checks}\label{sec:computer}

The supplement contains seven Python scripts. They use only the standard
library and run with Python~3.9 or later. Every decision is made in exact
arithmetic with integers and \texttt{fractions.Fraction}. No floating point
number enters a decision, and no step samples points of a continuous domain.
Finite lists of rational numbers are used only to search for multipliers
$\eta$, $e$, $v$, $\epsilon$ in valid upper bounds. A failed search causes
subdivision or an assertion error, never acceptance. The scripts stop with an
assertion error if any check fails, and print ``all checks passed''
otherwise.

\subsection{Exact tests}
Two helper routines decide polynomial inequalities on intervals.
\begin{itemize}
\item \texttt{quad\_nonneg(f, lo, hi)} recovers the coefficients of a
polynomial of degree at most two from its values at $-1,0,1$, confirms the
degree with the value at $3$, and decides exactly whether it is nonnegative on
$[\mathrm{lo},\mathrm{hi}]$ (endpoint values, and the vertex value when the
vertex is interior and the leading coefficient is positive).
\item \texttt{bernstein\_nonneg(f, lo, hi, deg)} computes the Bernstein
coefficients of a polynomial of degree at most $\deg$ on
$[\mathrm{lo},\mathrm{hi}]$ from $\deg+1$ equally spaced values by Newton
forward differences, confirms the degree with one more value, and accepts if
all coefficients are nonnegative. This is sufficient because the Bernstein
basis polynomials are nonnegative on the interval.
\end{itemize}
Monotonicity and convexity arguments in the lemmas reduce every continuous
range to finitely many such tests: endpoint tests in $s$
(\cref{lem:compact,lem:interp3}), corner tests in $(z,Y)$
(\cref{lem:rect2}), and polynomial tests in one variable.

Some of the certified inequalities hold with equality, so exact arithmetic is
needed. For example, at $s=0$ the bound of \cref{lem:compact} satisfies
$F_\eta(0)\ge kQ(0)+DQ(0)=H(N+k-H)/k^2$ for every $\eta$, because
$V(q,\eta)\ge q$. If $N\ge N_0$ and $H=\fl{(N+k)/2}$, the right side equals
$K=R$, so the test $F_\eta(0)\le R$ can only pass with equality. For $k=4$
and $(N,H)=(52,28)$, where $N=N_0$, the script \texttt{check\_k4.py} accepts
$\eta=1/4$ with $F_{1/4}(0)=R=49$ exactly. A version of the checks in floating
point arithmetic could not decide such cases.

\subsection{The scripts}
\begin{itemize}
\item \texttt{check\_easy.py} checks \eqref{eq:T1} or \eqref{eq:T2} for the
$188$ pairs $2\le k<N\le24$ with $N\le(k-1)^2$, for $(4,3)$ and $(5,3)$, and
for $k=4$, $5\le N\le11$. It also checks the identity of
\cref{lem:crossover} and the order of $M$ and $K$ on $290{,}870$ pairs.
\item \texttt{check\_k4.py} is the check in \cref{prop:four}: $1{,}422$ pairs,
$1{,}402$ compact intervals, no subdivision, $1{,}232$ half-line checks.
\item \texttt{check\_k3.py} is the check in \cref{prop:three}: $461$ pairs, of
which $12$ have $D=0$ and one is $(6,1)$; $344$ half-line checks; $482$
interval tests, including $17$ subdivisions and $3$ uses of
\cref{lem:special3}(1); the certificate of \cref{lem:certify} is used $2{,}779$
times in form (A) and $214$ times in form (B).
\item \texttt{check\_k2.py} is the check in \cref{prop:two-mid}: $69$ pairs
$(N,H)$ with $1\le H\le\min(N,7)$, two of them with $D=0$, $247$ initial
rectangles and $877$ rectangles in total, of which $25$
are accepted by (a), $20$ by (b), $24$ by (c), $192$ by (d) and $301$ by (e),
while $315$ are subdivided. It also checks the arithmetic of
\cref{lem:large2,lem:nohigh2,lem:ten}.
\item \texttt{enumerate\_k2.py} is the enumeration of \cref{lem:enum2}. The
numbers of candidate supports are $11$, $332$ and $30{,}202$ for $N=3,4,5$,
and the minima are $1/2$, $1/3$ and $1/4$.
\item \texttt{examples.py} builds the two patterns of \cref{prop:upper} for the
layer sizes of \cref{tab:configs}, evaluates them exactly, and evaluates strict
batches obtained by \cref{lem:strict} with $\delta=10^{-6}$.
\item \texttt{sanity\_k5.py} evaluates the endpoint and half-line bounds of
\cref{thm:many} exactly for all relevant $(N,H)$ with $5\le k\le9$ and for a
fixed pseudo-random sample with $10\le k\le300$. It is a consistency check of
the algebra and is not used in the proof.
\end{itemize}
A file \texttt{common.py} holds the shared routines. On a current laptop all
scripts together run in less than fifteen seconds.

\section{Two consequences}\label{sec:consequences}

\subsection{A required logit margin}
Fix $\beta>1$. Call a strict row \emph{$\beta$-separated} if $p_i\ge\beta p_j$
whenever $i\in S$ and $j\notin S$. For a softmax router this means that the
$k$-th largest logit exceeds the $(k+1)$-th by at least $\log\beta$.

\begin{corollary}\label{cor:margin}
Let $2\le k<N\le N_0$ and $\beta>1$. Over batches of $\beta$-separated strict
rows, $\inf L=N/(k(N-k+1))$.
\end{corollary}

\begin{proof}
The lower bound follows from \cref{thm:main}, since the batches form a subset.
For the upper bound, replace each row $(e_i,F\cup\{i\})$ of the vertex pattern
by $((1-\delta)e_i+\delta q,F\cup\{i\})$, where $q$ is proportional to
$\beta\one_{F\cup\{i\}}+\one_{[N]\setminus(F\cup\{i\})}$. These rows are
$\beta$-separated, and $C\to1/M$ as $\delta\to0$.
\end{proof}

Above $N_0$ the diffuse pattern is not $\beta$-separated in the limit, and the
infimum with a margin lies between $N/(kK)$ and $N/(kM)$. We do not determine
it.

\subsection{The expected loss of a random minibatch}
Let $\Pi$ be a probability distribution with finite support on the set of
strict rows. Draw $T$ rows independently from $\Pi$ and let $\hat L_T$ be the
loss of this batch. Let $x_i=\Pi(i\in S)$ and $P_i=\mathbb E_\Pi p_i$.

\begin{corollary}\label{cor:minibatch}
$\mathbb E\hat L_T=(N/k)\bigl[(1-1/T)x^\top P+T^{-1}\mathbb E_\Pi p(S)\bigr]$.
With $L_*=N/(kR)$,
\[
 \Bigl(1-\frac1T\Bigr)L_*+\frac1T\ \le\ \inf_\Pi\mathbb E\hat L_T\ \le\
 \Bigl(1-\frac1T\Bigr)L_*+\frac N{kT}.
\]
\end{corollary}

\begin{proof}
The formula follows by expanding $\hat x_i\hat P_i=T^{-2}\sum_{s,t}
\one[i\in S_s]p_{t,i}$: the $T(T-1)$ terms with $s\ne t$ have mean $x_iP_i$,
and the $T$ terms with $s=t$ have mean $\mathbb E\one[i\in S]p_i$. This is the
identity of Liu et al.\ \cite[eq.~(24)]{liu2027dead} for general $k$. A
distribution with finite support is a batch with real weights, so
$x^\top P\ge c_*=1/R$ by \cref{prop:stqp}. The $k$ largest entries of a
probability vector sum to at least $k/N$, so $p(S)\ge k/N$. This gives the lower
bound. For the upper bound, take $\Pi$ uniform on a strict batch with
$C\le c_*+\epsilon$ and use $p(S)\le1$.
\end{proof}

\section{Discussion}\label{sec:discussion}

\subsection{Scope}
\Cref{thm:main} concerns the score-level problem. Each token may receive any
strictly positive probability vector, and the selected set is its top $k$.
The value is an infimum over strict rows. Both extremal patterns use zero
probabilities, which strict rows can only approach. The lower bound holds for every subset of
this domain. Examples are routers given by a shared linear map on fixed inputs,
routers with a bounded logit range, and batches of a fixed size. The upper
bound may fail on such subsets. Other definitions of the loss give other
problems. Examples are $P_i$ computed from the renormalized weights of the
selected experts only, selection with additive bias terms, group-limited
selection, and counts taken after capacity drops.

\subsection{What a training experiment would add}
We ran no training experiment. The theorem bounds a loss. It does not say
that a trained router approaches either pattern, or how fast. An experiment
could record, during training with this loss, the per-expert selection
fractions, the mean probabilities, the number of experts that are never
selected, and whether a set of $k-1$ experts is selected on almost every token
with small probability. It could also compare layers below and above
$N_0=4k^2-3k$. Such measurements would show whether the two limiting patterns
are relevant in practice, which the present results cannot do.

\subsection{Open problems}
\begin{enumerate}
\item Classify all minimizers of the quadratic program. For $k\ge2$ we expect
that every minimizer is one of the two pure patterns, but we do not prove it
here.
\item Determine the infimum for a fixed batch size $T$. As constructed, the
vertex pattern uses $M$ rows of equal weight and the diffuse pattern uses $A$
rows of equal weight.
\item Determine the infimum with a required logit margin when $N>N_0$
(\cref{cor:margin}).
\item Find analytic proofs for the cases in \cref{tab:cert}, in particular
$k=2$ with $6\le N\le15$ and $k=3,4$ below $4k^2$.
\item Give a formal, machine-checked version of the proof.
\end{enumerate}

\bibliographystyle{amsplain}
\bibliography{switch-balancing-floor}

\end{document}